\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,graphicx,natbib}
\usepackage{color}
\definecolor{lemmatalink}{rgb}{0.1,0.25,0.55}
\usepackage[colorlinks,allcolors=lemmatalink]{hyperref}

\newsavebox{\lemmatabox}
\newcommand{\lemmatafit}[2][\linewidth]{\sbox{\lemmatabox}{$\displaystyle #2$}%
  \ifdim\wd\lemmatabox>#1\resizebox{#1}{!}{\usebox{\lemmatabox}}\else\usebox{\lemmatabox}\fi}
\DeclareUnicodeCharacter{2074}{\ensuremath{^{4}}}
\DeclareUnicodeCharacter{2081}{\ensuremath{_{1}}}
\DeclareUnicodeCharacter{2082}{\ensuremath{_{2}}}
\DeclareUnicodeCharacter{2088}{\ensuremath{_{8}}}
\DeclareUnicodeCharacter{2113}{\ensuremath{\ell}}
\DeclareUnicodeCharacter{2207}{\ensuremath{\nabla}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2229}{\ensuremath{\cap}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{2461}{\mbox{\textcircled{\scriptsize 2}}}
\DeclareUnicodeCharacter{2462}{\mbox{\textcircled{\scriptsize 3}}}
\DeclareUnicodeCharacter{03A9}{\ensuremath{\Omega}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\DeclareUnicodeCharacter{03BB}{\ensuremath{\lambda}}
\DeclareUnicodeCharacter{03BC}{\ensuremath{\mu}}
\DeclareUnicodeCharacter{03BD}{\ensuremath{\nu}}
\DeclareUnicodeCharacter{207B}{\ensuremath{^{-}}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}
\DeclareUnicodeCharacter{222A}{\ensuremath{\cup}}
\newtheorem{theorem}{Theorem}
\newtheorem*{theorem*}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem*{lemma*}{Lemma}

\newtheorem{proposition}{Proposition}
\newtheorem*{proposition*}{Proposition}

\newtheorem{corollary}{Corollary}
\newtheorem*{corollary*}{Corollary}

\newtheorem*{conjecture*}{Conjecture}

\newtheorem*{claim*}{Claim}

\newtheorem{definition}{Definition}
\newtheorem*{definition*}{Definition}

\newtheorem*{assumption*}{Assumption}

\newtheorem*{notation*}{Notation}

\newtheorem*{observation*}{Observation}

\newtheorem*{remark*}{Remark}

\newtheorem*{example*}{Example}

\newcommand{\lemmatatag}{}

\title{A near-cubic lower bound on the extension complexity of the spanning tree polytope}
\author{Nico Pelleriti \and Sebastian Pokutta}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Every real linear extended formulation of the spanning tree polytope of \(K_n\) has \(\Omega(n^3/(\ln n)^3)\) inequalities, without any symmetry assumption: more than \(n^3/(10^{90}(\ln n)^7)\) for \(\ln n\ge10^4\), and more than \(n^3/(10^{430}(\ln n)^3)\) for \(\ln\ln n\ge500000\). Together with the known \(O(n^3)\) upper bound this determines the polynomial exponent. Every single subtour row size \(n/16\le s\le n/8\) already gives this nonnegative-rank lower bound, even after deleting all rows tight on any of up to \(\lfloor s/4\rfloor\) arbitrary trees. The proof compares numerical contributions of the same factors on one tree, whereas the self-scaled bound on this layer is only \(O(n^2)\). A separate double-broom argument gives an asymptotically sharp fractional covering bound. Clique minors give \(\Omega(N^{3/2}/(\ln N)^3)\) on explicit subcubic graphs with strongly sublinear separators and, using external graph theorems, on random cubic graphs with high probability.
\end{abstract}
% The pointer to the entry, on the first page: the PDF omits the Lean listings and the
% verification panel.
\begin{center}\small
For the full entry, with the Lean formalization and its verification, see \url{https://lemmata.iol.berlin/abs/2612.00025}.
\end{center}

\phantomsection\label{lemmata-page-index}
\begin{quote}
\textbf{Note.}\enspace This entry formalizes results of the paper \emph{A Near-Cubic Lower Bound on the Extension
Complexity of the Spanning Tree Polytope} by Nico Pelleriti and Sebastian Pokutta
\citetext{\citealp{pelleriti2026near}}: the \hyperref[near-cubic]{near-cubic lower bound} (Theorem 1.1) and its form
for one row size after deleting tight rows (Theorem 1.2), the double-broom bound
(Theorem 1.3), the uniform cap on positive rectangles of the subtour slack matrix
(Theorem 4.10), the nonnegative-rank lower bound for the full slack matrix (Corollary 4.12),
the self-scaled bounds (Propositions 5.1 and 5.2), and the transfer to graph minors with the
\hyperref[sparse-graphs]{sparse-graph consequences} (Lemma A.1 and Corollary A.2).
The numbering follows the second arXiv version; the first, titled \emph{A Superquadratic Lower
Bound on the Extension Complexity of the Spanning Tree Polytope}, had the double-broom bound
as its main theorem. The \hyperref[three-log]{refinement to three logarithms} and the
\hyperref[sharp-layers]{sharper covering bounds} are subsequent additions, not statements of the
paper.
\end{quote}

The spanning tree polytope of \(K_n\) has extension complexity
\href{https://lemmata.iol.berlin/extended-formulations-core\#def-extended-formulations-core-xc}{Extension complexity} \textbf{between \(\Omega(n^3/(\ln n)^3)\) and \(O(n^3)\)}.
The upper bound is classical \citetext{\citealp{martin1991using}}. For formulations that respect vertex
relabeling, \(\binom n3\) inequalities are necessary (\href{https://lemmata.iol.berlin/spanning-tree-symmetric-ef\#cor-spanning-tree-symmetric-ef-exact-lp}{Exact LP lower bound},
see \citet{pokutta2026approximate}). The new lower bounds fix the polynomial exponent at three
\textbf{without symmetry}. The \hyperref[near-cubic]{first one} loses seven logarithms and holds from
\(\ln n\ge10^4\) on; its \hyperref[three-log]{refinement} loses three, but only from an astronomically
large threshold on. Whether the logarithmic loss can be removed remains open.

One row size suffices. The \hyperref[lemmata-page-near-cubic]{proof} chooses a tree after seeing the proposed
factorization. In this one column, omitting a vertex and omitting two adjacent vertices
impose incompatible requirements on the same numerical factors. In contrast, the separate
\hyperref[sharp-layers]{double-broom argument} determines the fractional rectangle covering number
up to a factor \(1+o(1)\), at the smaller order \(n^2\ln n\).

\section{Statements}

Throughout, \(P_n\) is the spanning tree polytope
\href{https://lemmata.iol.berlin/extended-formulations-core\#def-extended-formulations-core-spanning-tree-polytope}{Spanning tree polytope} of \(K_n\), and the full slack matrix
\(M_n\) \href{https://lemmata.iol.berlin/spanning-tree-min-split\#def-spanning-tree-min-split-matrix}{Full standard spanning-tree slack matrix} has a row for every subtour inequality
\(x(E(S))\le|S|-1\) with \(2\le|S|\le n-1\) and for every nonnegativity inequality, and a column for
every spanning tree \(T\); the subtour entries are \(M_n(S,T)=|S|-1-|E(T)\cap E(S)|\)
\citetext{\citealp{edmonds1971matroids}}. Write \(A_n\) for the subtour part and \(A_{n,s}\) for its restriction
to rows of cardinality \(s\), keeping all tree columns.

\section{The near-cubic bound}\label{near-cubic}

\begin{definition}[{{Integer threshold}}]\label{def-spanning-tree-xc-lower-bound-near-cubic}
For \(L=\ln n\ge10^4\), put
\[
\lemmatafit{R(n)=\left\lfloor\frac{n^3}{10^{90}L^7}\right\rfloor+1.}
\]
\end{definition}

\begin{theorem}[{{Unrestricted extension complexity}}]\label{thm-spanning-tree-xc-lower-bound-near-cubic}
For \(n>0\) and \(L=\ln n\ge10^4\), \(\operatorname{xc}(P_n)\ge R(n)\). Equivalently, every
real linear extension of \(P_n\) with \(r\) inequalities satisfies
\[
\lemmatafit{r>\frac{n^3}{10^{90}L^7}.}
\]
\end{theorem}

\begin{corollary}[{{Ordinary edge coordinates and explicit real matrices}}]\label{cor-spanning-tree-xc-lower-bound-matrix}
Under the same hypotheses, let \(E_n\) be the set of unordered pairs of \textbf{distinct} vertices.
If, in \(\mathbb R^{E_n}\),
\[
\lemmatafit{\{Py+t:y\in\mathbb R^d,\ Ay\le b,\ Ey=h\}
  =\operatorname{conv}\{\chi^T:T\text{ is a spanning tree of }K_n\},}
\]
then \(A\) has more than \(n^3/(10^{90}L^7)\) rows. The matrices and vectors are real, and \(d\)
and the number of equations are arbitrary. The extension need not be bounded.
\end{corollary}

\begin{corollary}[{{No fixed power saving}}]\label{cor-spanning-tree-xc-lower-bound-power}
For every \(\varepsilon,C>0\), all sufficiently large \(n\) and every extension of \(P_n\) with
\(r\) inequalities, \(C n^{3-\varepsilon}<r\).
\end{corollary}

\begin{theorem}[{{One linear-size layer separates nonnegative rank from the self-scaled bound}}]\label{thm-spanning-tree-xc-lower-bound-linear-layer}
For \(n>0\), \(\ln n\ge10^4\) and \textbf{every} integer \(n/16\le s\le n/8\),
\[
\lemmatafit{\begin{aligned}
 R(n)&\le\operatorname{rank}_+(A_{n,s})\le\operatorname{rank}_+(A_n)
       \le\operatorname{rank}_+(M_n)\le\operatorname{xc}(P_n),\\
 \tau_+(A_{n,s})&\le\mathrm e\,n(n-1).
\end{aligned}}
\]
\end{theorem}

\begin{theorem}[{{Deleting tight rows}}]\label{thm-spanning-tree-xc-lower-bound-residual}
Under the same hypotheses, choose any \(m\) spanning trees \(T_1,\ldots,T_m\) with \(4m\le s\).
Delete from \(A_{n,s}\) every row \(S\) for which \(T_i[S]\) is connected for at least one \(i\).
The remaining matrix, still with \textbf{all} tree columns, has nonnegative rank at least \(R(n)\).
\end{theorem}

\begin{proof}[{{\proofname\ (of \autoref{thm-spanning-tree-xc-lower-bound-residual} and \autoref{thm-spanning-tree-xc-lower-bound-linear-layer})}}]
In each chosen tree, at most \(n/s\) vertices meet all connected \(s\)-sets. Indeed, root the
tree and repeatedly pick a remaining connected \(s\)-set whose top vertex is deepest. Its top
vertex belongs to every remaining set intersecting it, so record the vertex and discard all
such sets. The picked sets are disjoint. Removing the recorded vertices for all \(m\) trees
leaves at least \(3n/4\) vertices, and every \(s\)-set there survives. The
\hyperref[lemmata-page-near-cubic]{numerical argument} proves the rank bound on this restriction, with tree
columns still spanning all of \(K_n\).

Take \(m=0\) for the layer result. Restrict factorizations to submatrices and use
\autoref{lem-spanning-tree-xc-lower-bound-bridge} and
\autoref{prop-spanning-tree-xc-lower-bound-layer-self-scaled}.
\end{proof}

\begin{proof}[{{\proofname\ (of \autoref{thm-spanning-tree-xc-lower-bound-near-cubic}, \autoref{cor-spanning-tree-xc-lower-bound-matrix} and \autoref{cor-spanning-tree-xc-lower-bound-power})}}]
Taking \(s=\lfloor n/8\rfloor\) in \autoref{thm-spanning-tree-xc-lower-bound-linear-layer}
gives the extension bound. Restoring the zero diagonal coordinates used in the formal
definition of \(P_n\) is linear and costs no inequalities. Finally \((\ln n)^7=o(n^\varepsilon)\)
for every \(\varepsilon>0\).
\end{proof}

For example, \(s=\lfloor n/8\rfloor\) permits \(\lfloor n/32\rfloor\) arbitrary trees.
The proof uses branching trees, not a restriction to trees of radius two.
The \hyperref[sparse-graphs]{clique-minor consequences} include a lower bound of order
\(N^{3/2}/(\ln N)^7\) on explicit subcubic graphs with \(N\) vertices.

\section{Three logarithms}\label{three-log}

A refinement of the same approach loses only three logarithms. Its explicit threshold
\(\ln\ln n\ge500000\) is astronomically large, so for all \(n\) of practical size the
\hyperref[near-cubic]{near-cubic bound} is the stronger statement.

\begin{definition}[{{Three-log threshold}}]\label{def-spanning-tree-xc-lower-bound-three-log}
For \(\ln\ln n\ge500000\), put
\[
\lemmatafit{R_3(n)=\left\lfloor\frac{n^3}{10^{430}(\ln n)^3}\right\rfloor+1.}
\]
\end{definition}

\begin{theorem}[{{Unrestricted extension complexity, three logarithms}}]\label{thm-spanning-tree-xc-lower-bound-three-log}
For \(n>0\) with \(\ln\ln n\ge500000\), \(\operatorname{xc}(P_n)\ge R_3(n)\). Equivalently, every
real linear extension of \(P_n\) with \(r\) inequalities satisfies
\[
\lemmatafit{r>\frac{n^3}{10^{430}(\ln n)^3}.}
\]
\end{theorem}

\begin{corollary}[{{Explicit real matrices}}]\label{cor-spanning-tree-xc-lower-bound-three-log-matrix}
If \(\ln\ln n\ge500000\), then in the setting of \autoref{cor-spanning-tree-xc-lower-bound-matrix}
the matrix \(A\) has more than \(n^3/(10^{430}(\ln n)^3)\) rows.
\end{corollary}

\begin{corollary}[{{Order \(n^3/(\ln n)^3\)}}]\label{cor-spanning-tree-xc-lower-bound-three-log-asymptotic}
For all sufficiently large \(n\), every extension of \(P_n\) with \(r\) inequalities satisfies
\(r>n^3/(10^{430}(\ln n)^3)\). In particular \(\operatorname{xc}(P_n)=\Omega(n^3/(\ln n)^3)\).
\end{corollary}

\begin{theorem}[{{One row size after deleting tight rows}}]\label{thm-spanning-tree-xc-lower-bound-three-log-residual}
Let \(\ln\ln n\ge500000\) and let \(s\) be an integer with \(n/16\le s\le n/8\). Choose any \(m\)
spanning trees \(T_1,\ldots,T_m\) with \(4m\le s\), and delete from \(A_{n,s}\) every row \(S\) for
which \(T_i[S]\) is connected for at least one \(i\). The remaining matrix, with \textbf{all} tree
columns, has nonnegative rank at least \(R_3(n)\).
\end{theorem}

\begin{theorem}[{{The same layer and the self-scaled bound}}]\label{thm-spanning-tree-xc-lower-bound-three-log-layer}
Under the same hypotheses on \(n\) and \(s\), \(\operatorname{rank}_+(A_{n,s})\ge R_3(n)\), while
\(\tau_+(A_{n,s})\le\mathrm e\,n(n-1)\).
\end{theorem}

\begin{proof}[{{\proofname\ (of \autoref{thm-spanning-tree-xc-lower-bound-three-log-residual} and \autoref{thm-spanning-tree-xc-lower-bound-three-log-layer})}}]
The deletion argument is the one for \autoref{thm-spanning-tree-xc-lower-bound-residual}: at
least \(3n/4\) vertices remain on which every \(s\)-set survives. On these rows the
\hyperref[lemmata-page-three-log]{three-log argument} excludes every nonnegative factorization with at most
\(n^3/(10^{430}(\ln n)^3)\) terms. For the layer take \(m=0\), and use
\autoref{prop-spanning-tree-xc-lower-bound-layer-self-scaled} for the self-scaled bound.
\end{proof}

\begin{proof}[{{\proofname\ (of \autoref{thm-spanning-tree-xc-lower-bound-three-log}, \autoref{cor-spanning-tree-xc-lower-bound-three-log-matrix} and \autoref{cor-spanning-tree-xc-lower-bound-three-log-asymptotic})}}]
Take \(s=\lfloor n/8\rfloor\) and \(m=0\), and use \autoref{lem-spanning-tree-xc-lower-bound-bridge}.
The matrix form follows as for \autoref{cor-spanning-tree-xc-lower-bound-matrix}, and the
threshold holds for all sufficiently large \(n\).
\end{proof}

The argument has a limit of its own: the explicit conditions under which it excludes a
factorization with \(r\) terms imply \(r(\ln n)^3<n^3\), for every choice of its parameters. So the
same bookkeeping cannot lose fewer than three logarithms. This is \texttt{ThreeLog.\allowbreak{}Criteria.\allowbreak{}ceiling} in
\texttt{NearCubic/\allowbreak{}Three/\allowbreak{}Ceiling.\allowbreak{}lean}; it is a statement about the proof, not about extension
complexity.

\section{The original double-broom bound}

\begin{definition}[{{Explicit bound}}]\label{def-spanning-tree-xc-lower-bound-explicit-bound}
For a natural number \(n\) let
\[
\lemmatafit{\beta(n)\ =\ \Bigl\lfloor\frac1{25}\binom n2\Bigl(\Bigl\lfloor\tfrac14\log_2n\Bigr\rfloor-3\Bigr)\Bigr\rfloor ,}
\]
where the inner difference is read as \(0\) if it is negative. For \(n\to\infty\) this is
\((\tfrac1{200}+o(1))\,n^2\log_2n\).
\end{definition}

\begin{theorem}[{{Superquadratic extension complexity, explicit form}}]\label{thm-spanning-tree-xc-lower-bound-explicit}
For every \(n\ge2^{20}\), every extended formulation of \(P_n\) has at least \(\beta(n)\) inequalities:
\(\operatorname{xc}(P_n)\ge\beta(n)\).
\end{theorem}

\begin{theorem}[{{Superquadratic extension complexity}}]\label{thm-spanning-tree-xc-lower-bound}
There is an absolute constant \(c>0\) such that \(\operatorname{xc}(P_n)\ge\lceil c\,n^2\log n\rceil\)
for all sufficiently large \(n\).
\end{theorem}

\begin{lemma}[{{Nonnegative rank and extension complexity}}]\label{lem-spanning-tree-xc-lower-bound-bridge}
For \(n\ge3\), the nonnegative rank \href{https://lemmata.iol.berlin/extended-formulations-core\#def-extended-formulations-core-nonneg-rank}{Nonnegative rank} of \(M_n\) is at
most \(\operatorname{xc}(P_n)\).
\end{lemma}

The original rank lower bound uses a weighted rectangle argument. A \emph{double broom} with spine \(a\)–\(t\)–\(b\) is
a spanning tree in which the \emph{hubs} \(a\) and \(b\) are adjacent to the \emph{middle vertex} \(t\) and every
other vertex is a leaf of \(a\) or of \(b\). For \(0<p\le\frac1{16}\), the \emph{planted experiment} \(\Pi_p\)
chooses an ordered triple \((a,b,t)\) of distinct vertices uniformly at random and gives every other
vertex independently one of three labels: \(\mathsf P\) (leaf of \(a\)) with probability \(\frac12\),
\(\mathsf S\) (leaf of \(b\), in the row) with probability \(p\), and \(\mathsf Q\) (leaf of \(b\), not in the
row) with probability \(\frac12-p\). It plants the row \(S\) consisting of \(a\), \(b\) and the vertices
with label \(\mathsf S\) together with the corresponding double broom \(T\); the planted entry has
slack \(M_n(S,T)=1\). The \emph{levels} are \(p_j=2^{-j}\) for \(4\le j\le j_1=\lfloor\frac14\log_2n\rfloor\),
and the weighting is \(\mu=\binom n2\sum_j\Pi_{p_j}\), of total mass \(\binom n2(j_1-3)\). A \emph{positive
rectangle} is a pair of a set \(\mathcal A\) of subtour rows and a set \(\mathcal B\) of spanning trees
with \(M_n(S,T)>0\) for all \(S\in\mathcal A\) and \(T\in\mathcal B\).

\begin{figure}[htbp]
\centering
\includegraphics[width=1\linewidth]{figure-1.pdf}
\caption[]{A planted entry \((S,T)\) of \(\Pi_p\). The vertices with label \(\mathsf P\) are leaves of \(a\); all
other vertices are leaves of \(b\), and those with label \(\mathsf S\) form the row \(S\) (shaded)
together with the two hubs. Hence \(T[S]\) consists of the isolated vertex \(a\) and a star at \(b\)
(thick), and \(M_n(S,T)=1\). The large ground \(X\) (frame) consists of all vertices without label
\(\mathsf P\).}\label{fig-spanning-tree-xc-lower-bound-planted}
\end{figure}

\begin{theorem}[{{Uniform rectangle cap}}]\label{thm-spanning-tree-xc-lower-bound-cap}
For every \(n\ge2^{20}\) and every positive rectangle \(\mathcal A\times\mathcal B\), the \(\mu\)-mass of
the planted entries in \(\mathcal A\times\mathcal B\) is less than \(25\).
\end{theorem}

\begin{corollary}[{{Superquadratic nonnegative rank}}]\label{cor-spanning-tree-xc-lower-bound-rank}
For every \(n\ge2^{20}\), the nonnegative rank of \(M_n\) is at least \(\beta(n)\).
\end{corollary}

\section{Proofs of the bridge and double-broom bound}

\begin{proof}[{{\proofname\ (of \autoref{lem-spanning-tree-xc-lower-bound-bridge})}}]
The rows of \(M_n\) are the slacks of the affine functions \(x\mapsto|S|-1-\sum_{e\in E(S)}x_e\) and
\(x\mapsto x_e\) at the incidence vectors of the spanning trees, so \(M_n\) is a slack matrix
\href{https://lemmata.iol.berlin/extended-formulations-core\#def-extended-formulations-core-slack-matrix}{Slack matrix} with nonnegative entries. For \(n\ge3\) the path
\(0-1-\dots-(n-1)\) and its relabeling by the transposition of \(0\) and \(1\) are spanning trees with
different incidence vectors. The lower bound through slack matrices
\href{https://lemmata.iol.berlin/extended-formulations-core\#thm-extended-formulations-core-slack-lower-bound}{The lower bound from a slack matrix} applies, and the convex hull of the incidence
vectors is \(P_n\).
\end{proof}

\begin{proof}[{{\proofname\ (of \autoref{thm-spanning-tree-xc-lower-bound-cap})}}]
Fix a positive rectangle with row set \(\mathcal A\). A planted entry in it must avoid every row of
\(\mathcal A\) that is connected in the planted double broom
(\autoref{fig-spanning-tree-xc-lower-bound-zeros}): (Z1) rows containing \(a\), \(b\) and \(t\); (Z2) rows
through \(a\) inside the leaves of \(a\) together with \(t\); and (Z3) rows through \(b\) inside the
\emph{large ground} \(X\) of all vertices without label \(\mathsf P\), with \(a\) removed. Apart from \(a,b,t\),
the set \(X\) is uniformly random at every level, and the vertices with label \(\mathsf S\) form a
\(2p\)-random subset of it.

\begin{figure}[htbp]
\centering
\includegraphics[width=1\linewidth]{figure-2.pdf}
\caption[]{The three kinds of rows \(A\) that are connected in a double broom; here \(P\) consists of \(a\) and its
leaves, and \(Q\) of \(b\) and its leaves. A positive rectangle that contains the planted entry has no
such row of the planted tree: these are the conditions (Z1)–(Z3).}\label{fig-spanning-tree-xc-lower-bound-zeros}
\end{figure}

\begin{enumerate}
\item \emph{Decoupling.} Given the row and the spine, avoiding the rows on the side of \(a\) is a decreasing
event in the set of leaves of \(a\), and avoiding the rows inside \(X\) is an increasing one. By
Harris' inequality \citetext{\citealp{harris1960lower}} the two events may be evaluated on two independent copies
of the leaf set. This gives a second, independent \emph{small ground} \(G\)
(\autoref{fig-spanning-tree-xc-lower-bound-grounds}).

\begin{figure}[htbp]
\centering
\includegraphics[width=0.75\linewidth]{figure-3.pdf}
\caption[]{The two grounds after decoupling. The small ground \(G\) consists of \(b\), \(t\), the vertices with
label \(\mathsf S\) and one copy of the leaves of \(a\); the large ground \(X\) consists of all vertices
outside the other copy. The first hub \(a\) lies in \(X\setminus G\), and the rest \(Y=S\setminus\{a\}\)
of the row lies in \(U=G\cap X\). A capture requires that \(\mathcal A\) has no row through \(a\) inside
\(\{a\}\cup(G\setminus Y)\) (condition (Z2)) and no row through \(b\) inside \(X\setminus\{a\}\)
(condition (Z3)); the outlined curves indicate such forbidden rows.}\label{fig-spanning-tree-xc-lower-bound-grounds}
\end{figure}
\item \emph{Implications on the large ground.} Let \(D_b(X)\) be the set of vertices other than \(b\) that lie
in every row of \(\mathcal A\) through \(b\) inside \(X\), and \(E_b(X)\) the set of vertices of \(X\) in
no such row. On a captured entry, \(a\in D_b(X)\subseteq S\), \(t\in E_b(X)\) and
\(S\cap E_b(X)=\emptyset\). These sets do not depend on the level
(\autoref{fig-spanning-tree-xc-lower-bound-implications}).

\begin{figure}[htbp]
\centering
\includegraphics[width=0.55\linewidth]{figure-4.pdf}
\caption[]{Implications on the large ground. The shaded sets are the rows of \(\mathcal A\) through \(b\) inside
\(X\), one of which is the planted row \(S\). Their common elements other than \(b\) form \(D_b(X)\), which
must contain the first hub \(a\); the vertices of \(X\) in none of them form \(E_b(X)\), which must
contain \(t\). Both sets depend only on \(X\) and \(b\), not on the level.}\label{fig-spanning-tree-xc-lower-bound-implications}
\end{figure}
\item \emph{Links on the small ground.} For a fixed first hub, the rows that pass the test on the side of
\(a\) form an intersecting family on \(G\cap X\). Call the \emph{link density} of a second hub \(b\) the
probability, for a \(q\)-random set avoiding \(E_b(X)\), of forming such a row together with \(b\);
here \(q\le4p\). Two links are cross-intersecting after projection to a common ground, and
cross-intersecting families satisfy \(\mu_q(\mathcal P)\mu_q(\mathcal Q)\le(q/(1-q))^2\). Hence at
most one hub has link density above \(3q\).
\item \emph{Regular hubs.} Call \(b\) regular if \(|D_b(X)|\ge2\), or if its link density is at most \(3q\). In
the first case the second implied label must lie in the row; in the second case the link is
sparse. Either way, with \(e=|E_b(X)|\) and \(x=|X|\), the probability of a capture with a regular
hub, given \(X\) and \(b\), is at most
\[
\lemmatafit{\frac{6\cdot2p\cdot e\,(1-2p)^{e-1}}{(x-1)(x-2)} .}
\]
Since \(e\) does not depend on the level and \(y\,e(1-y)^{e-1}\le2\bigl((1-\tfrac y2)^e-(1-y)^e\bigr)\),
the sum over the dyadic levels telescopes to at most \(12/((x-1)(x-2))\), whose mean is at most
\(48/((n-1)(n-2))\) (\autoref{fig-spanning-tree-xc-lower-bound-levels}).

\begin{figure}[htbp]
\centering
\includegraphics[width=0.9\linewidth]{figure-5.pdf}
\caption[]{The kernel \(e\,y(1-y)^{e-1}\) at the dyadic densities \(y=2^{-i}\), for three values of \(e=|E_b(X)|\).
For each \(e\) the kernel is of constant order only for \(y\approx1/e\), and its sum over all \(i\) is at
most \(2\). A rectangle is therefore effective at essentially one scale, while the planted entries
spread their mass evenly over \(\Theta(\log n)\) scales.}\label{fig-spanning-tree-xc-lower-bound-levels}
\end{figure}
\item \emph{Exceptional hubs.} Otherwise \(D_b(X)=\{a\}\) and the link of \(b\) is dense. The pairs \(\{v,w\}\)
with \(D_v(X)=\{w\}\) form a graph on \(X\). A row respects \(m\) disjoint such implications with
probability at most \(e^{-7pm/4}\), so a maximum matching of this graph has \(O(\log n/p)\) edges or
captures are negligible; its endpoints cover all edges. Hence \(a\) or \(b\) lies in a set of
\(O(\log n/p)\) vertices, and by step 3 there is at most one exceptional \(b\) for each \(a\). This
contributes \(O(\log n/(p^2n^3))\) per level (\autoref{fig-spanning-tree-xc-lower-bound-cover}).

\begin{figure}[htbp]
\centering
\includegraphics[width=0.85\linewidth]{figure-6.pdf}
\caption[]{The graph of the implications with a single implied label: an arrow \(v\to w\) means
\(D_v(X)=\{w\}\). A maximum matching is drawn thick, and its endpoints are circled; every arrow has
an endpoint among them. A row inside \(X\) must be closed under all arrows. If the matching is large
this is unlikely; otherwise its endpoints are few, and an exceptional pair of hubs must use one of
them.}\label{fig-spanning-tree-xc-lower-bound-cover}
\end{figure}
\end{enumerate}

Multiplying by \(\binom n2\) and summing gives at most
\(24n/(n-2)+50\sqrt n\ln n/(n-2)+o(1)<25\) for \(n\ge2^{20}\).
\end{proof}

\begin{proof}[{{\proofname\ (of \autoref{cor-spanning-tree-xc-lower-bound-rank})}}]
The supports of the rank-one terms of a nonnegative factorization of \(M_n\), restricted to the
subtour rows, are positive rectangles that cover all planted entries. By
\autoref{thm-spanning-tree-xc-lower-bound-cap} each of them carries mass at most \(25\), while the total
mass is \(\binom n2(\lfloor\frac14\log_2n\rfloor-3)\); this is the weighted covering bound
\href{https://lemmata.iol.berlin/extended-formulations-core\#thm-extended-formulations-core-weighted-cover}{The weighted covering bound} in the language of factorizations.
\end{proof}

\begin{proof}[{{\proofname\ (of \autoref{thm-spanning-tree-xc-lower-bound-explicit} and \autoref{thm-spanning-tree-xc-lower-bound})}}]
Combine \autoref{cor-spanning-tree-xc-lower-bound-rank} with
\autoref{lem-spanning-tree-xc-lower-bound-bridge}.
\end{proof}

\section{Binomial moments}

The proof of the cap in the accompanying manuscript averages over the sizes of random sets with the
following elementary estimates. The formal proof counts the outcomes of the experiments directly
and does not need them; they are formalized separately.

\begin{lemma}[{{Binomial moments}}]\label{lem-spanning-tree-xc-lower-bound-binomial}
Let \(Z\) be a binomial random variable with parameters \(N\) and \(\gamma\), where \(0<\gamma\le1\), and
let \(s\in\mathbb R\). Then \(\mathbb E[s^Z]=(1-\gamma+\gamma s)^N\),
\[
\lemmatafit{\mathbb E\Bigl[\frac1{(Z+1)(Z+2)}\Bigr]\le\frac1{(N+1)(N+2)\,\gamma^2}
\qquad\text{and}\qquad
\mathbb E\Bigl[\frac1{(Z+1)(Z+2)(Z+3)}\Bigr]\le\frac1{(N+1)(N+2)(N+3)\,\gamma^3} .}
\]
\end{lemma}

\begin{proof}[{{\proofname\ (of \autoref{lem-spanning-tree-xc-lower-bound-binomial})}}]
The first identity is the binomial theorem. For the second,
\(\binom Nk\frac1{(k+1)(k+2)}=\binom{N+2}{k+2}\frac1{(N+1)(N+2)}\), so the expectation equals
\(\frac1{(N+1)(N+2)\gamma^2}\sum_{k=0}^N\binom{N+2}{k+2}\gamma^{k+2}(1-\gamma)^{N-k}\), and the sum
consists of terms of the binomial expansion of \((\gamma+(1-\gamma))^{N+2}=1\). The third bound is
analogous.
\end{proof}

\section{The self-scaled bound}

The self-scaled bound \(\tau_+\) \href{https://lemmata.iol.berlin/extended-formulations-core\#def-extended-formulations-core-self-scaled}{Self-scaled bound} of
\citet{fawzi2015self} takes the values of the entries into account, unlike the rectangle covering
number. For the subtour slack matrix it has the same order.

\begin{definition}[{{Subtour slack matrix}}]\label{def-spanning-tree-xc-lower-bound-subtour-matrix}
The \emph{subtour slack matrix} \(M_n^\circ\) is the subtour part of \(M_n\): it has a row for every subtour
inequality, \(2\le|S|\le n-1\), a column for every spanning tree \(T\), and the entries
\(M_n^\circ(S,T)=|S|-1-|E(T)\cap E(S)|\).
\end{definition}

\begin{theorem}[{{The self-scaled bound, upper bound}}]\label{thm-spanning-tree-xc-lower-bound-self-scaled-upper}
For every \(n\ge2\),
\[
\lemmatafit{\tau_+(M_n^\circ)\ \le\ n(n-1)\,H_{n-2} ,}
\]
where \(H_k=\sum_{d=1}^k\frac1d\) is the \(k\)-th harmonic number.
\end{theorem}

\begin{theorem}[{{The self-scaled bound, lower bound}}]\label{thm-spanning-tree-xc-lower-bound-self-scaled-lower}
For every \(n\ge2^{20}\),
\[
\lemmatafit{\tau_+(M_n^\circ)\ \ge\ \frac1{25}\binom n2\Bigl(\Bigl\lfloor\tfrac14\log_2n\Bigr\rfloor-3\Bigr) .}
\]
\end{theorem}

\begin{corollary}[{{The self-scaled bound is of order n² log n}}]\label{cor-spanning-tree-xc-lower-bound-self-scaled}
There are absolute constants \(0<c\le C\) such that
\(c\,n^2\log n\le\tau_+(M_n^\circ)\le C\,n^2\log n\) for all sufficiently large \(n\).
\end{corollary}

\begin{proof}[{{\proofname\ (of \autoref{thm-spanning-tree-xc-lower-bound-self-scaled-upper} and \autoref{thm-spanning-tree-xc-lower-bound-self-scaled-lower})}}]
The lower bound is the weighted bound \href{https://lemmata.iol.berlin/extended-formulations-core\#thm-extended-formulations-core-self-scaled-weighted}{The weighted bound for the self-scaled bound}
for the planted entries with the weights \(\mu\): every positive rectangle captures mass less than
\(25\) \autoref{thm-spanning-tree-xc-lower-bound-cap}, and the total mass is
\(\binom n2(\lfloor\frac14\log_2n\rfloor-3)\).

For the upper bound, root a tree \(T\) at a vertex \(o\in S\). Then \(M_n(S,T)\) is the number of
\(j\in S\setminus\{o\}\) whose neighbor \(p_o(j)\) on the path to \(o\) lies outside \(S\). For \(o\ne j\)
and a nonempty mask \(D\) that avoids \(o\) and \(j\), the rows \(S\ni o,j\) with \(S\cap D=\emptyset\) and
the trees with \(p_o(j)\in D\) form a rectangle on which \(M_n\ge1\); its indicator matrix is a
dominated rank-one term, with the weight \(1/(|D|\binom{n-1}{|D|})\). If \(p_o(j)\notin S\), the masks
that count it are \(D=\{p_o(j)\}\cup D'\) with \(D'\subseteq[n]\setminus(S\cup\{p_o(j)\})\), of total
weight
\[
\lemmatafit{\sum_{d=0}^{m}\binom md\frac1{(d+1)\binom{n-1}{d+1}}\ =\ \frac1{|S|},\qquad m=n-1-|S| ,}
\]
so the sum over the roots \(o\in S\) gives \(M_n(S,T)\) exactly. The masks of one pair \((o,j)\) have
total weight \(\sum_{d=1}^{n-2}\binom{n-2}d\big/\bigl(d\binom{n-1}d\bigr)\le H_{n-2}\). The weight
\(1/(d\binom{n-1}d)=\int_0^1s^{d-1}(1-s)^{n-1-d}\,ds\) is that of a mask in which every vertex other
than \(o\) and \(j\) lies independently with probability \(s\), averaged with the density \((1-s)/s\).
\end{proof}

The weights \(1/(d\binom{n-1}d)\) and the identity for their sums appear in the lower bound of
Aprile and Cslovjecsek on the size of class covers \citetext{\citealp{aprile2018some}, Theorem 3.26}. Kaibel and
Averkov used class covers to cover the support of \(M_n^\circ\) by \(O(n^2\log n)\) rectangles
\citetext{\citealp{aprile2018some}, Theorem 3.29}; the rectangles of the proof above are contained in theirs.

\section{Consequences for sparse graphs}\label{sparse-graphs}

\begin{definition}[{{Spanning tree polytope of a graph}}]\label{def-spanning-tree-xc-lower-bound-graph-tree-polytope}
For a finite connected graph \(G\), let \(P_{\rm ST}(G)\) be the convex hull of the incidence vectors
of its spanning trees. As for \(P_n\), coordinates of unordered pairs that are not edges of \(G\)
are identically zero.
\end{definition}

\begin{lemma}[{{Transfer through graph minors}}]\label{lem-spanning-tree-xc-lower-bound-minor-face}
If \(G\) and \(H\) are finite connected graphs and \(H\) is a minor of \(G\), then \(P_{\rm ST}(H)\) is
affinely isomorphic to a face of \(P_{\rm ST}(G)\). In particular,
\(\operatorname{xc}(P_{\rm ST}(H))\le\operatorname{xc}(P_{\rm ST}(G))\).
\end{lemma}

\begin{proof}[{{\proofname\ (of \autoref{lem-spanning-tree-xc-lower-bound-minor-face})}}]
Take disjoint connected branch sets for \(H\) in \(G\). While some vertex is uncovered,
connectivity gives an edge from a covered vertex to an uncovered one. Adjoin the latter to the
branch set at the covered end. The branch sets now partition \(V(G)\).

Fix a spanning tree inside each branch set and let \(F\) be the union of their edges. Choose one
representative edge of \(G\) per edge of \(H\), forming a set \(R\). Take the face defined by
\(x_e=1\) for \(e\in F\) and \(x_e=0\) for \(e\notin F\cup R\). These equations define a face because
\(0\le x_e\le1\) throughout \(P_{\rm ST}(G)\). Every spanning tree of \(H\) lifts to a spanning tree
of \(G\) by taking its representatives and \(F\). Conversely, contracting \(F\) in a spanning tree
of this face gives a spanning tree of \(H\). Thus projection onto \(R\) maps the face onto
\(P_{\rm ST}(H)\); the inverse fills in the fixed coordinates. The fixing equations add no
inequalities to any extension, so the extension complexity cannot increase.
\end{proof}

\begin{corollary}[{{Near-cubic bound in the clique-minor order}}]\label{cor-spanning-tree-xc-lower-bound-near-minor}
If a finite connected graph \(G\) contains a \(K_t\) minor with \(t>0\) and \(\ln t\ge10^4\), then
\(\operatorname{xc}(P_{\rm ST}(G))\ge R(t)\).
\end{corollary}

\begin{corollary}[{{Near-three-halves bound in the number of vertices}}]\label{cor-spanning-tree-xc-lower-bound-near-sqrt}
For every \(b>0\), if a connected graph \(G\) on sufficiently many vertices \(N\) contains a
\(K_t\) minor with \(t\ge b\sqrt N\), then
\[
\lemmatafit{\operatorname{xc}(P_{\rm ST}(G))\ge
 \left\lfloor\frac{b^3 N\sqrt N}{10^{90}(\ln N)^7}\right\rfloor+1.}
\]
\end{corollary}

\begin{proof}[{{\proofname\ (of \autoref{cor-spanning-tree-xc-lower-bound-near-minor} and \autoref{cor-spanning-tree-xc-lower-bound-near-sqrt})}}]
Apply \autoref{lem-spanning-tree-xc-lower-bound-minor-face} and
\autoref{thm-spanning-tree-xc-lower-bound-near-cubic}. For the second result take
\(N\ge\lceil(\exp(10^4)/b)^2\rceil\). Use \(t^3\ge b^3N\sqrt N\) and \(\ln t\le\ln N\);
the disjoint nonempty branch sets give \(t\le N\).
\end{proof}

The original result also applies at a smaller threshold:

\begin{corollary}[{{Clique-minor lower bound}}]\label{cor-spanning-tree-xc-lower-bound-clique-minor}
If a finite connected graph \(G\) contains \(K_t\) as a minor and \(t\ge 2^{20}\), then
\(\operatorname{xc}(P_{\rm ST}(G))\ge\beta(t)\).
\end{corollary}

\begin{proof}[{{\proofname\ (of \autoref{cor-spanning-tree-xc-lower-bound-clique-minor})}}]
Apply \autoref{lem-spanning-tree-xc-lower-bound-minor-face} and
\autoref{thm-spanning-tree-xc-lower-bound-explicit} to \(K_t\).
\end{proof}

\begin{corollary}[{{Clique minors of order at least a constant times \(\sqrt N\)}}]\label{cor-spanning-tree-xc-lower-bound-minor-n-log-n}
For each \(b>0\), there are constants \(c_b>0\) and \(N_b\) such that if a connected graph \(G\) on
\(N\ge N_b\) vertices contains a \(K_t\) minor with \(t^2\ge bN\), then
\(\operatorname{xc}(P_{\rm ST}(G))\ge\lceil c_bN\log N\rceil\).
\end{corollary}

\begin{proof}[{{\proofname\ (of \autoref{cor-spanning-tree-xc-lower-bound-minor-n-log-n})}}]
For sufficiently large \(N\), the hypothesis makes \(t\) large enough for
\autoref{thm-spanning-tree-xc-lower-bound}. Also \(t^4\ge b^2N^2\ge N\) when \(N\ge1/b^2\), so
\(\log t\ge\tfrac14\log N\). Combine this with \(t^2\ge bN\) and the transfer lemma.
\end{proof}

\subsection{Two explicit families}

\begin{corollary}[{{Once-subdivided cliques}}]\label{cor-spanning-tree-xc-lower-bound-subdivision}
For the graph obtained by subdividing each edge of \(K_k\) once, the spanning tree polytope has
extension complexity \(\Omega(N\log N)\) in the number of vertices \(N=k+\binom{k}{2}\).
\end{corollary}

\begin{proof}[{{\proofname\ (of \autoref{cor-spanning-tree-xc-lower-bound-subdivision})}}]
Assign each subdivision vertex to one of the endpoints of its original edge. This gives a
spanning model of a \(K_k\) minor. Since \(N\le2k^2\), the square-root clique-minor bound applies.
\end{proof}

The \textbf{crossbar} \(X_k\) for \(k\ge1\) has two layers of a \(k\times k\) array. Keep only the row edges in the
first layer, the column edges in the second, and the rungs joining the two copies of each cell.
There are \(N=2k^2\) vertices, and the maximum degree is at most three. The construction uses the
row-and-column minor model for the double grid from \citet{wood2011clique} (Section 3), without needing
the other grid edges.

\begin{corollary}[{{Crossbars}}]\label{cor-spanning-tree-xc-lower-bound-crossbar}
The spanning tree polytopes of \(X_k\) have extension complexity \(\Omega(N\log N)\) in their
number of vertices \(N=2k^2\).
\end{corollary}

\begin{proof}[{{\proofname\ (of \autoref{cor-spanning-tree-xc-lower-bound-crossbar})}}]
For branch set \(i\), take row \(i\) of the first layer and column \(i\) of the second, joined by
the diagonal rung. For \(i\ne j\), the rung at \((i,j)\) joins branch sets \(i\) and \(j\). This gives
a \(K_k\) minor. The square-root clique-minor bound applies with \(b=1/2\).
\end{proof}

\begin{corollary}[{{Three-log bound in the clique-minor order}}]\label{cor-spanning-tree-xc-lower-bound-three-log-minor}
If a finite connected graph \(G\) contains a \(K_t\) minor with \(t>0\) and \(\ln\ln t\ge500000\),
then \(\operatorname{xc}(P_{\rm ST}(G))\ge R_3(t)\).
\end{corollary}

\begin{corollary}[{{Square-root clique minors, three logarithms}}]\label{cor-spanning-tree-xc-lower-bound-three-log-sqrt}
For every \(b>0\), if a connected graph \(G\) on sufficiently many vertices \(N\) contains a \(K_t\)
minor with \(t\ge b\sqrt N\), then
\[
\lemmatafit{\operatorname{xc}(P_{\rm ST}(G))\ge
 \left\lfloor\frac{b^3 N\sqrt N}{10^{430}(\ln N)^3}\right\rfloor+1.}
\]
\end{corollary}

\begin{proof}[{{\proofname\ (of \autoref{cor-spanning-tree-xc-lower-bound-three-log-minor} and \autoref{cor-spanning-tree-xc-lower-bound-three-log-sqrt})}}]
As for the near-cubic bound, with \autoref{thm-spanning-tree-xc-lower-bound-three-log} in place of
\autoref{thm-spanning-tree-xc-lower-bound-near-cubic}. For the second result take
\(N\ge\lceil(\exp(\exp(500000))/b)^2\rceil\), so that \(t\ge\exp(\exp(500000))\).
\end{proof}

\begin{corollary}[{{Stronger bounds for both explicit families}}]\label{cor-spanning-tree-xc-lower-bound-near-families}
For \(k>0\) and \(\ln k\ge10^4\), both the crossbar \(X_k\) and the once-subdivided \(K_k\) have
spanning tree polytopes of extension complexity at least \(R(k)\).
\end{corollary}

The same branch sets give this by \autoref{cor-spanning-tree-xc-lower-bound-near-minor}. Both
families therefore give \(\Omega(N^{3/2}/(\ln N)^7)\) since \(N\le2k^2\). The explicit
lower bound \(\beta(k)\) also holds for \(k\ge2^{20}\).

\begin{corollary}[{{Three logarithms for both explicit families}}]\label{cor-spanning-tree-xc-lower-bound-three-log-families}
For \(k>0\) with \(\ln\ln k\ge500000\), both the crossbar \(X_k\) and the once-subdivided \(K_k\) have
spanning tree polytopes of extension complexity at least \(R_3(k)\).
\end{corollary}

The same branch sets give this by \autoref{cor-spanning-tree-xc-lower-bound-three-log-minor}, and
hence \(\Omega(N^{3/2}/(\ln N)^3)\) for both families.

\subsection{Graph-class and probabilistic consequences}

The following deductions use the checked transfer above. The separator and expansion
arguments and the cited random-graph and expander theorems are not formalized here.

\textbf{A single class answers four linear-size questions.} Every \(m\)-vertex subgraph of a crossbar
has a half-balanced separator of size at most \(3\sqrt m\). For \(m\ge1\), set
\(L=\lceil\sqrt m\rceil\) and remove a row residue class modulo \(L\) containing at most \(m/L\)
vertices. The remaining strips have at most \(L-1\) rows and no edges between strips. If any
vertices remain, order them strip by strip and by column within each strip. Remove the column
slice of the median vertex in its strip, at cost at most \(2(L-1)\). The vertices before and after
this slice each number at most \(m/2\) and have no edges between them.

The class of all subgraphs of the \(X_k\) also has bounded density and polynomial expansion. In a
radius-\(r\) shallow minor model, each branch set lies above at most \((2r+1)^2\) cells, hence has at
most \(6(2r+1)^2\) outgoing edges. This bounds the density of every \(r\)-shallow minor in the class.
Together with the subcubic degree bound and \autoref{cor-spanning-tree-xc-lower-bound-crossbar}, this
answers negatively the four questions of \citet{aprile2021smaller} (Section 5) on linear extension
complexity under strongly sublinear separators, bounded expansion, bounded maximum degree, and
bounded density. It does \textbf{not} refute their Conjecture 14 for proper minor-closed classes: the
crossbars have clique minors of unbounded order.

\textbf{Random regular graphs.} For fixed \(d\ge3\), a uniformly random simple labelled \(d\)-regular graph
on \(N\) vertices is connected with high probability \citetext{\citealp{wormald1981asymptotic}} and has a clique minor
of order \(\Omega(\sqrt N)\) with high probability \citetext{\citealp{fountoulakis2009minors}, Theorem 1}, as
\(N\to\infty\) through \(dN\) even. Its spanning tree polytope therefore has extension complexity
\(\Omega(N^{3/2}/(\ln N)^7)\) with high probability by
\autoref{cor-spanning-tree-xc-lower-bound-near-sqrt}. The case \(d=3\) answers the specific random-cubic question
of \citet{aprile2021smaller} (Section 5); \autoref{cor-spanning-tree-xc-lower-bound-subdivision} answers their
other test case.

\textbf{Expansion-sensitive bound.} Write \(h_s(G)=\min_{1\le |S|\le s}|\partial_G S|/|S|\), where
\(\partial_G S\) is the edge boundary, and \(h(G)=h_{N/2}(G)\). For \(0<\varepsilon<1/2\) and \(N,d\)
sufficiently large in terms of \(\varepsilon\), suppose \(G\) has maximum degree at most \(d\) and
both \(h(G)\ge\varepsilon d\) and \(h_{\varepsilon N}(G)\ge(1/2+\varepsilon)d\).
\citet{krivelevich2021complete} (Theorem 1.1) gives a clique minor of order
\(\Omega_\varepsilon(\sqrt{Nd/\log d})\), so the transfer gives
\(\operatorname{xc}(P_{\rm ST}(G))=\Omega_\varepsilon((Nd/\log d)^{3/2}/(\ln N)^7)\).
With only the global expansion hypothesis and \(d\ge3\), their Theorem 1.2 and the same transfer
give \(\Omega_\varepsilon(N^{3/2}/(\ln N)^7)\) for sufficiently large \(N\).

\section{Sharper bounds and a single row size}\label{sharp-layers}

The dyadic argument above mixes many row sizes. Is the logarithm a cost of covering them
simultaneously? For fractional covers, yes. For integral covers and nonnegative rank, \textbf{one
size already suffices}. The \hyperref[lemmata-page-sharp]{companion proof} explains the common tree construction
and the two different counting arguments. In this section \(L=\ln n\) and all logarithms are natural.

\begin{definition}[{{Trees of radius at most two}}]\label{def-spanning-tree-xc-lower-bound-radius-two}
A tree has radius at most two if some vertex is at distance at most two from every vertex.
\end{definition}

Write \(A_n=M_n^\circ\) for the subtour matrix and \(A_{n,s}\) for its restriction to rows
\(|S|=s\). A superscript \(\le 2\) restricts either matrix to trees of radius at most two.
Write \(\operatorname{rc}(A)\) for the integral rectangle covering number
\href{https://lemmata.iol.berlin/extended-formulations-core\#def-extended-formulations-core-rectangle-cover-number}{Rectangle covering number} of the support. A \emph{fractional cover}
assigns nonnegative weights to finitely many positive rectangles so that each positive entry
receives total weight at least one. Its cost is the sum of the weights.

\subsection{Fractional covers of the whole matrix}

\begin{definition}[{{Global bound}}]\label{def-spanning-tree-xc-lower-bound-sharp}
Put \(B(n)=\binom n2(L-60\ln L-105)\).
\end{definition}

\begin{theorem}[{{The leading term of the fractional covering number}}]\label{thm-spanning-tree-xc-lower-bound-sharp-fractional}
For all sufficiently large \(n\), every fractional cover of \(A_n^{\le 2}\) costs at least \(B(n)\),
and \(A_n\) has a fractional cover of cost at most \(\binom n2 H_{n-2}\).
\end{theorem}

\begin{proof}[{{\proofname\ (of \autoref{thm-spanning-tree-xc-lower-bound-sharp-fractional})}}]
For the lower bound we sample the cover to get a multicover, then add auxiliary stars to
our double brooms. For each spine, the zeros in its column restrict the rectangles that can
cover a planted row. Summing over planting probabilities charges a candidate vertex the
reciprocal of the number of possible middle vertices. The \hyperref[lemmata-page-sharp]{counting argument}
proves the resulting lower bound.

For the upper bound take an unordered pair \(u,v\) and a nonempty mask \(D\) outside that pair.
Use rows containing both endpoints and avoiding \(D\), and trees whose \(u\)–\(v\) path hits \(D\).
This is a positive rectangle. Give it weight \(1/(d\binom{n-2}d)\) for \(d=|D|\).
If \(T[S]\) is disconnected, at least \(|S|-1\) pairs are in different components. For each,
fix one vertex of its path outside \(S\). The total weight of masks avoiding \(S\) and containing
that vertex is
\[
\lemmatafit{\sum_{d=1}^{n-|S|}\frac{\binom{n-|S|-1}{d-1}}{d\binom{n-2}d}=\frac1{|S|-1}}
\]
by the same binomial identity as in \autoref{thm-spanning-tree-xc-lower-bound-self-scaled-upper}.
This covers the entry. Each pair costs \(H_{n-2}\); Lean uses both orientations with half weight.
\end{proof}

Restriction preserves a cover, so both fractional covering numbers are
\((1+o(1))\binom n2\ln n\). This sharpens the leading lower coefficient in
\autoref{def-spanning-tree-xc-lower-bound-explicit-bound} by a factor \(100\ln 2\), without changing the order.

\begin{corollary}[{{Self-scaled lower bound}}]\label{cor-spanning-tree-xc-lower-bound-sharp-self-scaled}
For all sufficiently large \(n\), \(\tau_+(A_n)\ge B(n)\).
\end{corollary}

\begin{corollary}[{{Nonnegative rank and unrestricted extension complexity}}]\label{cor-spanning-tree-xc-lower-bound-sharp-rank-xc}
For all sufficiently large \(n\), each of \(\operatorname{rank}_+(A_n)\),
\(\operatorname{rank}_+(M_n)\) and \(\operatorname{xc}(P_n)\) is at least \(\lceil B(n)\rceil\).
\end{corollary}

\begin{proof}[{{\proofname\ (of \autoref{cor-spanning-tree-xc-lower-bound-sharp-self-scaled} and \autoref{cor-spanning-tree-xc-lower-bound-sharp-rank-xc})}}]
In a dominated decomposition \(A_n=\sum_i w_i R_i\), each \(R_i\) is nonnegative, rank at most
one and bounded entrywise by \(A_n\). At a positive entry the weights of the atoms meeting it
must sum to at least one. Their supports therefore give a fractional cover of the same cost,
which we restrict to the shallow columns. Take the infimum and use
\href{https://lemmata.iol.berlin/extended-formulations-core\#thm-extended-formulations-core-self-scaled-le-nonneg-rank}{The self-scaled bound and the nonnegative rank}, row restriction, and
\autoref{lem-spanning-tree-xc-lower-bound-bridge}.
\end{proof}

\subsection{Integral covers on one layer}

\begin{definition}[{{Single-layer bound}}]\label{def-spanning-tree-xc-lower-bound-layer}
Write \(s=k+2\) and put \(D(n,k)=\binom n2(\ln k-34\ln L-105)\).
\end{definition}

\begin{theorem}[{{One row size, even on shallow trees}}]\label{thm-spanning-tree-xc-lower-bound-single-layer}
For all sufficiently large \(n\) and \textbf{every} integer \(k\) with \(L^{40}\le k\le n/L^{20}\),
\[
\lemmatafit{\left\lceil D(n,k)\right\rceil\le \operatorname{rc}(A_{n,k+2}^{\le 2})
\le \operatorname{rank}_+(A_{n,k+2}^{\le 2}).}
\]
\end{theorem}

\begin{proof}[{{\proofname\ (of \autoref{thm-spanning-tree-xc-lower-bound-single-layer})}}]
Fix the tree before choosing the \(k\) extra vertices. If the candidate list is too short and
the error probabilities are small, delete the listed vertices and use Harris' inequality
\citetext{\citealp{harris1960lower}} to find an uncovered \(k\)-set. Summing the resulting inequalities over
deletion thresholds, rather than over row sizes, gives the logarithm. See the
\hyperref[fixed-size-deletion]{single-layer argument}. The rank inequality is
\href{https://lemmata.iol.berlin/extended-formulations-core\#thm-extended-formulations-core-rectangle-cover-bound}{The rectangle covering bound}.
\end{proof}

\begin{corollary}[{{Polynomial row sizes}}]\label{cor-spanning-tree-xc-lower-bound-polynomial-layer}
For every fixed \(0<\alpha<1\) and all sufficiently large \(n\),
\[
\lemmatafit{\operatorname{rank}_+(A_{n,\lfloor n^\alpha\rfloor}^{\le 2})
\ge \left\lceil\binom n2(\alpha L-34\ln L-107)\right\rceil .}
\]
\end{corollary}

\begin{corollary}[{{The full leading lower bound from one layer}}]\label{cor-spanning-tree-xc-lower-bound-large-layer}
For \(s=2+\lfloor n/L^{20}\rfloor\) and all sufficiently large \(n\),
\[
\lemmatafit{\begin{aligned}
\left\lceil\binom n2(L-54\ln L-106)\right\rceil
 &\le \operatorname{rc}(A_{n,s}^{\le 2})\le \operatorname{rank}_+(A_{n,s}^{\le 2})\\
 &\le \operatorname{rank}_+(A_n)\le \operatorname{rank}_+(M_n)\le \operatorname{xc}(P_n).
\end{aligned}}
\]
\end{corollary}

\begin{proof}[{{\proofname\ (of \autoref{cor-spanning-tree-xc-lower-bound-polynomial-layer} and \autoref{cor-spanning-tree-xc-lower-bound-large-layer})}}]
In the first case \(k=\lfloor n^\alpha\rfloor-2\) is eventually in the stated interval and
\(\ln k\ge\alpha L-2\). In the second, \(k=\lfloor n/L^{20}\rfloor\) gives
\(\ln k\ge L-20\ln L-1\). Apply \autoref{thm-spanning-tree-xc-lower-bound-single-layer}, restrict
factorizations to submatrices, and use \autoref{lem-spanning-tree-xc-lower-bound-bridge}.
\end{proof}

\begin{proposition}[{{A quadratic self-scaled bound on every layer}}]\label{prop-spanning-tree-xc-lower-bound-layer-self-scaled}
For all \(2\le s<n\), even with all tree columns, \(\tau_+(A_{n,s})\le \mathrm e\,n(n-1)\).
\end{proposition}

\begin{proof}[{{\proofname\ (of \autoref{prop-spanning-tree-xc-lower-bound-layer-self-scaled})}}]
Use the rooted rectangles from \autoref{thm-spanning-tree-xc-lower-bound-self-scaled-upper}.
For each ordered pair of distinct endpoints, draw a mask by including each vertex independently
with probability \(q=1/s\). Discard masks meeting the endpoints and divide the remaining weights by
\(sq(1-q)^s\). Each escaping parent is counted with weight \(1/s\) per root, so the sum is exactly
the slack. The cost per pair is \((1-q)^2/(sq(1-q)^s)=(1+1/(s-1))^{s-2}\le\mathrm e\).
\end{proof}

Thus fractional covers and the self-scaled bound both have quadratic upper bounds on layers
whose nonnegative rank is superquadratic. A uniform \(O(n^2)\) nonnegative factorization per
layer is impossible. The nonnegative rank at a fixed small size such as \(s=3\) remains open.

\section{Remarks}

The support of \(M_n\) can be covered by \(O(n^2\log n)\) positive rectangles
\citetext{\citealp{khoshkhah2018combinatorial}}, so the rectangle covering number, and the fractional one, are of
order \(n^2\log n\). Thus neither covering number can yield the near-cubic bound. Aprile noted that this leaves room for an \(\Omega(n^2\log n)\) lower bound by
rectangle covering \citetext{\citealp{aprile2018some}, Section 3.6}. By \autoref{cor-spanning-tree-xc-lower-bound-self-scaled} the same holds for the self-scaled
bound, which also sees the values of the entries. In the \textbf{original} double-broom experiment,
the levels cannot go below density \(n^{-1/2}\) while retaining a constant cap: for \(m\) disjoint pairs of vertices, the rows
that contain exactly one pair and no other vertex of the pairs form a positive rectangle that
captures mass of order \(1/(np^2)\) at density \(p\approx1/m\).

\section{Formalization}

The numerical result is stated in \texttt{NearCubic/\allowbreak{}Statement.\allowbreak{}lean}. \texttt{NearCubic/\allowbreak{}Results.\allowbreak{}lean} proves
the uniform layer, deletion, extension, ordinary matrix and power bounds. \texttt{NearCubic/\allowbreak{}Minors.\allowbreak{}lean}
transfers them to graphs. The \hyperref[lemmata-page-near-cubic]{proof guide} maps the construction and the
numerical inequality to their Lean modules. The three-log refinement is stated in
\texttt{NearCubic/\allowbreak{}ThreeLogStatement.\allowbreak{}lean} and proved in \texttt{NearCubic/\allowbreak{}ThreeLogResults.\allowbreak{}lean}, from the
modules in \texttt{NearCubic/\allowbreak{}Three/\allowbreak{}}. These build on the shared lemmas in \texttt{NearCubic/\allowbreak{}Branching/\allowbreak{}} and
on an intermediate development with five logarithms in \texttt{NearCubic/\allowbreak{}Five/\allowbreak{}}; the
\hyperref[lemmata-page-three-log]{second guide} describes them.

The original statements are in \texttt{Statement.\allowbreak{}lean}, stated with the extension complexity and the spanning tree
polytope of the core entry and the full slack matrix of the entry on the nonnegative rank of the
spanning-tree slack matrix. \texttt{Bridge.\allowbreak{}lean} proves \autoref{lem-spanning-tree-xc-lower-bound-bridge}. The
directory \texttt{Cap/\allowbreak{}} contains the proof of the uniform cap, ported to this archive from a stand-alone
formalization: the product witness and its total mass (\texttt{Witness.\allowbreak{}lean}, \texttt{Levels.\allowbreak{}lean}), the
decoupling (\texttt{Bias.\allowbreak{}lean}, \texttt{Plant.\allowbreak{}lean}), the bound for regular hubs (\texttt{RegularTotal.\allowbreak{}lean}), the link
lemma (\texttt{CrossBiased.\allowbreak{}lean}, \texttt{DenseLink.\allowbreak{}lean}), the exceptional hubs (\texttt{ExceptionalCover.\allowbreak{}lean},
\texttt{Charges.\allowbreak{}lean}) and the assembly (\texttt{FullLower.\allowbreak{}lean}). The directory \texttt{Proof/\allowbreak{}} contains four files
shared with the first, longer formalization of the bound: the weighted rank bound, the planted
tree, and the matching lemma.

For sparse graphs, \texttt{MinorStatement.\allowbreak{}lean} defines branch-set models and the graph-specific
spanning tree polytope. \texttt{MinorModel.\allowbreak{}lean} grows a model to cover the graph, \texttt{MinorTrees.\allowbreak{}lean}
checks the spanning tree correspondence, and \texttt{Minor.\allowbreak{}lean} proves the face isomorphism and
extension-complexity monotonicity. \texttt{Crossbar.\allowbreak{}lean} and \texttt{Subdivision.\allowbreak{}lean} verify the explicit
models, vertex counts, and the crossbar's maximum degree. \texttt{SparseGraphs.\allowbreak{}lean} proves the
explicit and asymptotic lower bounds.

The follow-up uses \texttt{Sharp/\allowbreak{}Matrices.\allowbreak{}lean} and \texttt{Sharp/\allowbreak{}Fractional.\allowbreak{}lean} for the restrictions and
fractional covers. \texttt{Sharp/\allowbreak{}SharpStatement.\allowbreak{}lean} gives the statements; \texttt{Sharp/\allowbreak{}Refinements.\allowbreak{}lean}
proves them from the two counting arguments and the mask constructions. The
\hyperref[lemmata-page-sharp]{companion page} maps the steps to the intermediate modules. In particular, the
fractional lower bound quantifies over all finite covers as follows:

\section{How one row size can cost a logarithm}\label{lemmata-page-sharp}

The two \hyperref[sharp-layers]{lower bounds} use the same trees. What changes is the order in
which we choose a row. To bound \textbf{fractional} covers we average over many probabilities of
including a vertex. To bound \textbf{integral} covers we fix the size, inspect the rectangles that
can use a given tree, and choose a row that avoids them. The logarithm now comes from varying
the number of vertices we are prepared to delete, not from varying the size of the row.

This page gives the argument behind \autoref{thm-spanning-tree-xc-lower-bound-sharp-fractional} and
\autoref{thm-spanning-tree-xc-lower-bound-single-layer}. File names refer to the \texttt{Sharp/\allowbreak{}} directory.
Use \(L=\ln n\), \(z=L^{-5}\) and \(\lambda=3/4\). We work for sufficiently large \(n\); the numerical
estimates in \texttt{Scales.\allowbreak{}lean} allow \(L\ge10^{20}\) and \(n\ge L^{100}\). We can assume the proposed
cover costs at most \(n^2 L\), since otherwise the lower bounds already hold.

\subsection{A common family of trees}

\textbf{Reduce to a polynomial number of rectangles.} For the integral problem let \(r\) be the
number of rectangles and \(m=1\). For the fractional problem the shallow matrix has a positive
entry for \(n\ge3\) (take the two endpoints of a length-two path in a star), so the cost \(C\)
of any cover is at least one. Draw
\(r=\lceil(1+2/L)mC\rceil\) independent rectangles with probabilities proportional to their
weights, where \(m=n^5\). Each positive entry is hit with probability at least \(1/C\) per draw.
For a hit count \(Z\), the exponential moment at \(-1/L\) gives
\[
\lemmatafit{\Pr(Z<m)\le \exp\left(\frac mL-\frac r{(L+1)C}\right)
\le \exp\left(-\frac{m}{L(L+1)}\right).}
\]
There are at most \(2^{n^3}\) positions, so one sample covers every positive entry at least
\(m\) times. Thus \(r\le n^{12}\) in both cases and \(r\le(1+3/L)mC\), taking \(C=r\) for the
integral case. The multiplicity matters: rounding to an ordinary cover would lose the leading
constant. See \texttt{Sparsify.\allowbreak{}lean} and \texttt{Application.\allowbreak{}lean}.

\textbf{Choose auxiliary stars.} For a row family \(\mathcal A\) define its completion density by
\[
\lemmatafit{d_q(I)=\Pr\{\exists S\in\mathcal A:\ I\subseteq S\subseteq I\cup Y_q\},}
\]
where \(Y_q\) includes each vertex independently with probability \(q\). Call \(a\) \emph{eligible} if
\(d_{4z}(\{a\})<1/128\). Repeatedly reserve disjoint stars on a set \(D\) of vertices. Once a
row of a rectangle lies in a single star and contains its center, no tree containing that star
can belong to the rectangle: the row has slack zero. For the other rectangles use only rows
avoiding \(D\) and recompute the densities.

Here is why \(|D|\le n/L\) suffices. Among families still having more than \(n/8\) ineligible
vertices, some center is ineligible for at least an eighth of the families. A sample at rate
\(L^{-3}\) completes each such singleton with probability at least \(7/8\): take the union of
independent trials at rate \(4z\), using that completion is increasing. By the first moment
bound one can use at most \(2n/L^3\) leaves and complete at least half the families at that
center. Use only leaves outside the earlier stars. Each step removes at least a sixteenth of
the remaining problem families, and deleting vertices cannot increase a completion density.
After \(\lceil256L\rceil\) steps there are none. From now on an eliminated family is treated
as empty; each surviving family has at most \(n/8\) ineligible vertices. See \texttt{Trim.\allowbreak{}lean}.

\textbf{Expose a tree before a row.} Sample \(Y=Y_\lambda\) and put \(X=Y\setminus D\). We will
choose one such \(X\), common to the entire cover. For every ordered triple of distinct vertices
\(b,a,t\in X\), make a tree with spine \(a\)–\(t\)–\(b\). Attach \(X\setminus\{a,b,t\}\) to \(b\),
the other vertices outside \(D\) and \(X\) to \(a\), and each reserved star by its center to \(t\).
The tree has radius at most two. Every row
\[
\lemmatafit{S=\{a,b\}\cup R,\qquad R\subseteq X\setminus\{a,b,t\},}
\]
has slack one. In particular the \emph{same} tree works for every choice of \(R\).

For each family let \(F_b\) be the vertices in \(X\setminus\{b\}\) forced by \(b\) in all rows
of the family contained in \(X\), and let \(E_b\) be the vertices of \(X\) excluded from every
such row through \(b\). Write \(d=|E_b|\). If a rectangle uses this column, then
\(a\in F_b\) and \(t\in E_b\): any row in \(X\) through \(b\) that omits \(a\) or contains \(t\)
is connected. Also, no row through \(a\) can have all its other vertices outside \(X\) and \(D\).
These are the two star tests in \texttt{Stars.\allowbreak{}lean} and \texttt{Veto.\allowbreak{}lean}.

\subsection{How much one rectangle can contribute}

Call a pair \emph{robust} if \(d_{2z}(\{u,v\})\ge1/64\), and a triple \emph{robust} if
\(d_z(\{u,v,w\})\ge1/32\). For each \(b\) form a graph \(H_b\) on the vertices, joining \(a\) to
\(v\) when \(\{a,v\}\) and \(\{a,b,v\}\) are both robust. The vertex \(b\) is isolated. The graphs
use the families after the star deletions but \textbf{before} sampling \(Y\).

For every singleton, pair or triple \(I\) passing the relevant density test, we can complete \(I\)
using added vertices of either color, even forbidding any one added vertex. More precisely, for
every \(v\) there is a row \(I\subseteq S\subseteq I\cup(Y\setminus\{v\})\) and likewise with
\(Y^c\) in place of \(Y\). Forbidding \(v\) decreases the starting probability by at most \(4z\). Repeating
independent trials up to the smaller color density \(1/4\) makes the failure probability at most
\(\exp(-30L)\) per test. A union bound over the polynomially many tests, and concentration of
\(|Y|\), give these properties and \(|X|\ge(\lambda-2/L)n\) except with probability at most
\(1/(10L)\).

For a rectangle using the column, the two star tests now imply that both hubs are eligible,
that \(N_{H_b}(a)\subseteq X\), and that \(X\setminus\{a\}\) is independent in \(H_b\). For example,
a neighbor outside \(X\) would let us complete the robust pair on the \(a\) side, while an edge in
\(X\setminus\{a\}\) would let us complete the corresponding triple on the \(b\) side avoiding \(a\).
Call the spine \emph{live} for that rectangle if these conditions and \(a\in F_b\), \(t\in E_b\) hold.
A live spine lists the \(h=|N_{H_b}(a)|\) neighbors of \(a\) as candidates. Charge \(h/d\) to it;
nonlive spines contribute zero. For fixed \(b,a\) there are at most \(d\) possible vertices \(t\).
The sum of charges for one rectangle is therefore bounded by \(\sum_{b\in X}g(H_b,X)\), where
\[
\lemmatafit{g(H,X)=\sum_{a\in X}\deg_H(a)\,
 \mathbf1\{N_H(a)\subseteq X,\ X\setminus\{a\}\text{ independent in }H\}.}
\]

\begin{lemma}[{{The graph estimate}}]\label{lem-spanning-tree-xc-lower-bound-link-score}
For every finite simple graph \(H\), \(\mathbb E\,g(H,Y_\lambda)\le 2\lambda^2=9/8\).
A single edge attains equality.
\end{lemma}

\begin{proof}[{{\proofname\ (of \autoref{lem-spanning-tree-xc-lower-bound-link-score})}}]
Induct on the vertex count. An edgeless graph scores zero. Choose a maximum-degree vertex
\(c\), of degree \(j\ge1\). If its component is a star centered at \(c\), the expected score of
that component is
\[
\lemmatafit{j\lambda^{j+1}+j\lambda^2(1-\lambda)^{j-1}\le9/8}
\]
by checking \(j=1,2,3\) and then using monotonicity. If there are edges elsewhere, each of the
two parts can contribute only if the other part induces no edge, an independent event of
probability at most \(1-\lambda^2=7/16\). If there are no other edges, the star bound suffices.

Otherwise some neighbor of \(c\) has another neighbor, so \(j\ge2\). The term at \(c\) requires
that other neighbor to be absent in addition to the closed neighborhood being present
(if these requirements conflict, the term is zero). Its expectation is at most
\(243/1024\), since \(i\lambda^{i+1}\le243/256\). Each neighbor's term requires all other
neighbors of \(c\) to be absent, so their total is at most
\((243/256)j(1-\lambda)^{j-1}\le243/512\). For terms outside the closed neighborhood, the event
\(c\notin Y\) contributes at most \((1-\lambda)9/8\) by induction after deleting \(c\). When \(c\) is present,
these terms require every neighbor of \(c\) absent and cost at most
\(\lambda(1-\lambda)^j9/8\) by induction off the closed neighborhood. The four bounds sum to
less than \(9/8\).
\end{proof}

Since \(b\) is isolated, imposing \(b\in Y\) costs a further factor \(\lambda\). No edge uses \(D\),
so deleting \(D\) cannot increase the score. Averaging over the good samples gives a common \(X\)
with

\begin{equation}
\label{eq-spanning-tree-xc-lower-bound-budget}
\lemmatafit[\dimexpr\linewidth-4em\relax]{\sum_{i=1}^r\ \sum_{b,a,t\text{ live for }i}\frac{h_i}{d_i}
 \le (2\lambda^3+1/L)nr .}
\end{equation}

See \texttt{Graph.\allowbreak{}lean}, \texttt{Ground.\allowbreak{}lean}, \texttt{Prepare.\allowbreak{}lean} and \texttt{Prices.\allowbreak{}lean}. The constant \(2\) here
is what gives the leading \(\binom n2\) below.

\subsection{Captures without a listed vertex}

We give the error estimates used in both counts. Take \(p=k/n\) with \(L^{40}\le k\le n/L^{20}\)
and an integer threshold \(L^6/p\le U\le n/L^{28}\). A \emph{capture} means the spine is live and
\(\{a,b\}\cup R\) belongs to the family. It is necessary, not sufficient, for a rectangle to
cover the planted entry. Call \((a,b)\) \emph{rich} if at least \(n/2\) vertices extend it to a robust
triple. Call a vertex \emph{weak} for this pair if it does not extend it to a robust triple.

\textbf{Rare failures.} Discard a capture if \(d>U\), if the implications \(v\to w\) for \(w\in F_v\)
have no vertex cover of size at most \(8U\), or if the pair is not rich and \(R\) contains fewer
than \(k/100\) weak vertices. Suppose \(W\subseteq X\setminus\{a,b,t\}\) has size at least
\(5n/8\) and \(|X\setminus W|\le(1-1/L)U+3\). For independent sampling of \(R\) inside \(W\) at
any rate in \([p,2p]\), the discarded event has probability at most
\[
\lemmatafit{3\exp(-pU/(10000L)).}
\]
Indeed, in the first case the row must avoid the surviving exclusions, at least \(U/L-3\) of
them. In the second, a maximal matching gives at least \(U\) disjoint implications in \(W\);
each is violated independently with probability at least \(p/2\). In the third, at least \(n/8\)
weak vertices remain, so the binomial lower tail applies. See \texttt{Failures.\allowbreak{}lean}.

\textbf{Increasing events.} For each family let \(Q_i(Y')\) be the event that \emph{some} \(R\subseteq Y'\)
inside \(X\), avoiding \(a,b\) and all listed vertices of that family, gives a nondiscarded capture.
We do not require \(|R|=k\) in this event. This projection is increasing, even though membership
in the original row family need not be. At rate \(4p\) its probability is bounded by a number
\(P_i=P_i(b,a,t)\) such that

\begin{equation}
\label{eq-spanning-tree-xc-lower-bound-penalties}
\lemmatafit[\dimexpr\linewidth-4em\relax]{\sum_{b,a,t} P_i\le 10^{12}\left(nU(p/z)^2+U^2p/z^4\right).}
\end{equation}

Here and below spine sums are over distinct vertices in \(X\). We explain the estimate, since
an error merely linear in \(p\) for every pair would lose the logarithm.

\begin{lemma}[{{Two sampling rates}}]\label{lem-spanning-tree-xc-lower-bound-two-level}
Let \(F\) be an increasing event on subsets, with \(\Pr_z(F)\le1/32\) and
\(\Pr_z(F(Y_z\cup\{v\}))\le1/16\) for every \(v\). If \(0<q\le z/2\) and \(z\le1/2\), then
\(\Pr_q(F)\le10^6(q/z)^2\).
\end{lemma}

\begin{proof}[{{\proofname\ (of \autoref{lem-spanning-tree-xc-lower-bound-two-level})}}]
Write \(f=\mathbf1_F\), \(u=\mathbb E_q f\) and \(\rho=q/z\). Couple \(Y_q\subseteq Y_z\) by
adding absent vertices independently at rate \((z-q)/(1-q)\). Expand
\(\mathbb E[f(Y_z)\mid Y_q]=\mathbb E_z f+B+R\) in centered products of the bits at rate \(q\),
with \(B=\sum_v c_v(\mathbf1_{v\in Y_q}-q)\) linear and \(R\) of degree at least two.
The squared norm on degree \(j\) contracts by \((q(1-z)/(z(1-q)))^j\), by independence and
the one-bit covariance. Hence \(\mathbb E_q B^2\le\rho\) and \(\mathbb E_q R^2\le\rho^2\).
Monotonicity and the forced-coordinate bounds give \(0\le c_v\le1/16\).

Put \(x=\mathbb E_q(fB)\) and \(y=\mathbb E_q(fB^2)\). The conditional expectation is one on
\(F(Y_q)\), so Cauchy–Schwarz gives
\[
\lemmatafit{u\le u/32+x+\rho\sqrt u,\qquad x^2\le uy.}
\]
On expanding \(B^2\), its off-diagonal part has squared norm at most \(2\rho^2\) by orthogonality.
For the diagonal use \((\xi-q)^2=(1-2q)(\xi-q)+q(1-q)\) and
\(\mathbb E_q[f(\xi-q)]\ge0\) for each bit. Thus \(y\le x/16+\rho u+2\rho\sqrt u\).
If \(\sqrt u>1000\rho\), these inequalities imply \(x\ge u/2\) and simultaneously
\(x/2\le y\le x/16+u/100\), a contradiction.
\end{proof}

This finite expansion is in \texttt{Tensor.\allowbreak{}lean}, \texttt{Noise.\allowbreak{}lean}, \texttt{Spectral.\allowbreak{}lean}, \texttt{Moments.\allowbreak{}lean}
and \texttt{TwoLevel.\allowbreak{}lean}. To see how it enters \autoref{eq-spanning-tree-xc-lower-bound-penalties},
set \(P_i=0\) unless the spine is live, \(d\le U\) and the small vertex cover exists. Otherwise
apply these cases in order (\texttt{Requests.\allowbreak{}lean}, \texttt{Robust.\allowbreak{}lean}, \texttt{Penalties.\allowbreak{}lean}):

\begin{enumerate}
\item If \(|F_b|\ge3\), take \(P_i=(4p)^{|F_b|-1}\): all forced vertices except \(a\) must be
sampled. Summing over \(a\in F_b\) costs \(O(p^2)\) per \(b\) before counting \(t\).
\item For a rich pair take \(P_i=pU\ge1\). There are at most \(100/z^3\) such ordered pairs with
eligible endpoints in a family, as explained below.
\item Call \((a,b)\) exceptional if \(\{a,b\}\) is robust or some robust triple \(\{a,b,v\}\) has
\(\{a,v\}\) nonrobust. For an exceptional pair that is not rich, take \(P_i=10^4p/z\).
At least \(k/100\) weak vertices must be sampled and complete the triple to a row. For each
such vertex the probability is at most \(4p\cdot4p/z\): sample it and use the sparse
completion bound on the other bits. The latter bound follows by repeating independent
trials up to rate \(z\). Summing over the vertices gives the claim since \(k=np\).
\item Otherwise, apply \autoref{lem-spanning-tree-xc-lower-bound-two-level} at \(q=4p\) to the event
that \(\{a,b\}\) can be completed after removing the listed vertices from the sample. Its
probability at \(z\) is at most \(1/64\). Forcing one extra vertex either has no effect or
adds at most \(1/32\), since every robust triple extension is listed. Take
\(P_i=10^{10}(p/z)^2\).
\end{enumerate}

For the counts in cases 2 and 3, a first sample at rate \(z\) can find a robust extension,
then a second independent sample at the same rate can complete it. More than \(1/z\) robust
triple extensions would therefore make the base pair robust. Similarly each eligible vertex
has at most \(1/(2z)\) robust pair partners. At an eligible vertex, the graph of robust triples
through it has matching number at most \(1/z^2\) by the same two-sample argument with disjoint
pairs. Thus it has a vertex cover of size at most \(2/z^2\).

For fixed eligible \(a\), restrict this last graph to its nonrobust pair partners. Its maximum
degree is at most \(1/z\), so its nonisolated vertices, together with the robust pair partners,
give at most \(20/z^3\) exceptional choices of \(b\). The \(8U\)-vertex implication cover then
gives at most \(200U/z^3\) exceptional ordered choices in case 3: either \(b\) is in the cover
and forces at most two choices of \(a\), or \(a\) is in the cover. For rich pairs, count incidences
with eligible third vertices. Each rich pair is robust and has at least \(3n/8\) eligible
extensions. For each eligible third vertex, the possible pairs meet a cover of size \(2/z^2\)
and have maximum degree \(1/(2z)\) on eligible endpoints. Double counting gives the claimed
rich-pair bound. Counting at most \(U\) choices for \(t\) now gives
\autoref{eq-spanning-tree-xc-lower-bound-penalties}.

\subsection{Fractional covers: vary the sampling rate}

Fix a spine. For each admissible integer \(k\) use \(p=k/n\), \(U=\lceil L^6/p\rceil\) and
sample \(R\) at rate \(p\) off the spine in \(X\). Here \(k\) indexes a \textbf{rate}, not an imposed
cardinality. Every \(R\) gives at least \(m\) captures. Each capture not charged to a failure or
\(Q_i\) must hit a listed vertex while avoiding the \(d_i-1\) exclusions other than \(t\). Thus
\texttt{FractionalCharge.\allowbreak{}lean} gives, summing over the rectangles for which the spine is live,
\[
\lemmatafit{(1-1/L)m\le\sum_i h_i p(1-p)^{d_i-1}+\sum_i P_i.}
\]
The exponentially small failures fit in \(m/L\). After summing over spines, the penalties cost
at most \(n^3m/L\) by \autoref{eq-spanning-tree-xc-lower-bound-penalties}, \(r\le2mn^2L\),
\(pU\le2L^6\) and \(UL^{30}\le n\). There remain at least \((\lambda^3-10/L)n^3m\) units in the
first sum over all spines. Divide by \(k\) and sum over \(k\). Each listed vertex costs at most
\[
\lemmatafit{\frac1n\sum_{k=1}^n(1-k/n)^{d_i-1}\le\frac1{d_i},}
\]
by telescoping consecutive \(d_i\)-th powers. The harmonic sum over \(L^{40}\le k\le n/L^{20}\)
is at least \(L-60\ln L-5\).

\subsection{Integral covers: vary the deletion threshold}\label{fixed-size-deletion}

Now fix \(k\), \(p=k/n\), and a spine. For every admissible \(U\), list the candidates of all live
rectangles with \(d_i\le U\), counting repetitions. With \(h_i=0\) on nonlive spines, we claim
\[
\lemmatafit{(1-1/L)U\le \sum_{i:\,d_i\le U} h_i+\frac{L^3}{p}\sum_i P_i .}
\]
If not, delete the listed vertices and the spine from \(X\) to get \(W\). Fewer than
\((1-1/L)U\) candidates were deleted, so the failure bounds still hold. Also
\(\sum_i P_i<pU/L^3\). This excludes case 2 above, and all other penalties are at most \(1/2\).
By Harris' inequality \citetext{\citealp{harris1960lower}} the probability at rate \(4p\) of avoiding \textbf{all} the
increasing events \(Q_i\) is at least
\[
\lemmatafit{\prod_i(1-\Pr_{4p}(Q_i))\ge \exp(-2\textstyle\sum_i P_i).}
\]
Avoidance is decreasing, so it survives intersection with \(W\) and uniform thinning to \(k\)
vertices whenever at least \(k\) survive. Thus, for a uniform \(k\)-subset \(R\) of \(W\),
\[
\lemmatafit{\Pr(\text{no }Q_i(R))\ge \exp(-2\textstyle\sum_i P_i)-\Pr(|Y_{4p}\cap W|<k)
 \ge \exp(-2\textstyle\sum_i P_i)-\exp(-k/100).}
\]
The discarded failures need not be monotone. For those, condition instead on size \(k\)
at rate \(k/|W|\in[p,2p]\). The binomial
mass at its mode is at least \(1/(|W|+1)\). Now
\[
\lemmatafit{\exp(-k/100)+3r(n+1)\exp(-pU/(10000L))<\exp(-2pU/L^3)}
\]
by \(pU\ge L^6\), \(U\le n/L^{28}\) and \(r\le n^2L\). Some \(k\)-set therefore avoids all the
requests and all the failures. It misses every listed vertex by construction, so its row is
uncovered. This proves the claim (\texttt{Deletion.\allowbreak{}lean}, \texttt{SliceChoice.\allowbreak{}lean}).

Summing over spines and using \autoref{eq-spanning-tree-xc-lower-bound-penalties} leaves at least
\((\lambda^3-10/L)n^3U\) listed vertices with multiplicities. Divide by \(U(U+1)\) and sum over
\(L^6/p\le U\le n/L^{28}\). Each candidate costs at most
\(\sum_{U\ge d_i}1/(U(U+1))=1/d_i\). This time the harmonic sum is at least
\(\ln k-34\ln L-5\), \textbf{at the one fixed row size} \(k+2\).

\subsection{The common last step}

Write \(u=L-60\ln L-5\) in the fractional case and \(u=\ln k-34\ln L-5\) in the integral case.
In both cases \autoref{eq-spanning-tree-xc-lower-bound-budget} yields
\[
\lemmatafit{(\lambda^3-10/L)n^3mu\le(2\lambda^3+1/L)nr.}
\]
Using \(r\le(1+3/L)mC\) and \(u\le L\) gives \(C\ge\binom n2(u-100)\). This is where the absolute
loss \(105\) comes from. The aggregation and rounding are in \texttt{SumCost.\allowbreak{}lean}, \texttt{Prices.\allowbreak{}lean},
\texttt{Integrate.\allowbreak{}lean} and \texttt{Scales.\allowbreak{}lean}; \texttt{Counting.\allowbreak{}lean} supplies the probability estimates for both
arguments, and \texttt{Application.\allowbreak{}lean} applies them to actual covers of the two slack matrices.

\section{Comparing omissions in one tree column}\label{lemmata-page-near-cubic}

The \hyperref[near-cubic]{near-cubic bound} concerns exact nonnegative factorizations.
Covering positive entries is easier: the whole subtour support has a cover of size
\(O(n^2\log n)\) \citetext{\citealp{khoshkhah2018combinatorial}}. What does a factorization have to do that a
cover does not? In a fixed tree column \(T\), the \textbf{same} coefficient \(v_j(T)\) multiplies the
row function \(f_j\) at every row. We will compare weighted sums of entries in one such column.
The true slacks differ by one unit more than the factors can supply.

This page explains the proof in \texttt{NearCubic/\allowbreak{}}. We start with the numerical contradiction,
then explain how the tree is chosen. The tree depends on the proposed factorization; the
argument is not a rank lower bound for a one-column matrix.

\subsection{The tree and the unit difference}

Write \(L=\ln n\ge10^4\), \(n/16\le s\le n/8\). The \hyperref[near-cubic]{deletion argument}
leaves a set of at least \(3n/4\) vertices on which every \(s\)-set is a row. Within this set take
\(H\) of size \(2s+d\), with \(d=\lfloor n/(10^6L)\rfloor\). Assume there are
\(r\le n^3/(10^{90}L^7)\) nonnegative products. On \(s\)-sets in \(H\) we have
\[
\lemmatafit{|S|-1-|E(T[S])|=\sum_{j=1}^r f_j(S)v_j(T).}
\]
Normalize each nonzero left function by its maximum on these rows and absorb that maximum in
\(v_j\). At a maximizing row every term is bounded by the slack, so \(0\le v_j(T)\le n\).
Replace a zero product by two zero functions. Extend \(f_j\) by zero to all other sets, and
write \(\mathcal A_j=\{S:f_j(S)>0\}\). A single connected \(T[S]\) with \(S\in\mathcal A_j\)
forces \(v_j(T)=0\) (\texttt{Normalize.\allowbreak{}lean}).

Take \(k=\lceil100L\rceil\), a set \(F\subseteq H\) of size \(2s\), and distinct labels in \(F\)
for the following \(4k\) core vertices:

\begin{itemize}
\item arrange the centers \(c_1,\ldots,c_k\) in a path;
\item at each center add the path \(c_i\)–\(y_i\)–\(x_i\)–\(A_i\);
\item attach each remaining vertex of \(F\) to one of the endpoints \(A_i\), and each vertex outside
\(F\) to \(c_1\).
\end{itemize}

Let \(B\) be the core, \(I=B\setminus\{A_1,\ldots,A_k\}\) and \(E\) the \(3k-1\) edges inside \(I\).
For \(p\in I\) put \(d_p=\deg_I(p)-1+\mathbf1_{\{p\text{ is an }x_i\}}\). Start with the
whole core and any subset of the free leaves in \(F\). This is a connected row whenever its
size is \(s\). Omitting \(p\) gives slack \(d_p\) and omitting adjacent \(p,q\) gives slack
\(d_p+d_q-1\), in each case on reaching size \(s\). The common edge is lost only once.
Put \(P=\sum_{pq\in E}(d_p+d_q-1)\). Counting incidences gives
\[
\lemmatafit{\sum_p d_p=4k-2,\qquad
 \sum_p d_p^2-P=|E|-\sum_p d_p+k=1,\qquad 0\le P\le15k.}
\]
These are the tree and slack calculations in \texttt{Tree.\allowbreak{}lean}, \texttt{Slack.\allowbreak{}lean} and \texttt{Gap.\allowbreak{}lean}.

Use a uniform subset \(Z\) of \(F\setminus B\) and write
\[
\lemmatafit{g_j(J)=\mathbb E_Z f_j((B\setminus J)\cup Z),\qquad
 M_m=\Pr[\operatorname{Bin}(2s-4k,1/2)=s-4k+m].}
\]
Do \textbf{not} condition on the row size. The zero extension contributes the factor \(M_{|J|}\)
when we reconstruct the slack. In particular \(g_j(\varnothing)=0\) if \(v_j(T)>0\).

\subsection{What the chosen tree must do}

Set \(\tau=n^{-500}\) and \(\eta=1/(500k)\). We choose one tree for which, for every \(j\) with
\(v_j(T)>0\),

\begin{equation}
\label{eq-spanning-tree-xc-lower-bound-omissions}
\lemmatafit[\dimexpr\linewidth-4em\relax]{\sum_{p\in I}d_p g_j(\{p\})\le
 (1+\eta)\sum_{pq\in E}g_j(\{p,q\})+(4k-2)\tau .}
\end{equation}

Multiply by \(v_j(T)\) and sum over \(j\). Reconstructing the single and double omissions yields
\[
\lemmatafit{(P+1)M_1\le (1+\eta)P M_2+r(4k-2)n\tau.}
\]
The ratio \(M_2/M_1=(s-1)/(s-4k+2)\) is at most \(1+\eta\).
For \(m=s-4k+1\), getting exactly \(m\) heads on \(2m\) fair coins and then \(4k-2\) tails shows
\(M_1\ge2^{-(4k-2)}/(2m+1)\ge n^{-405}\). Thus the additive term is at most \(M_1/4\).
But \(((1+\eta)^2-1)P<1/4\). The two errors cannot account for one extra unit. See
\texttt{Mass.\allowbreak{}lean}, \texttt{Bin.\allowbreak{}lean} and \texttt{Sum.\allowbreak{}lean}.

\subsection{Comparing the contribution of one product}

The construction below supplies each \(f_j\) with two lists of subsets of \(F\),
\(\mathcal L_j\subseteq\mathcal W_j\). For the chosen labels, the members of \(\mathcal W_j\)
inside \(B\) use at most three labels in total, and no triple of \(\mathcal L_j\) in \(B\)
contains an edge of \(E\). Fix \(j\) with \(v_j(T)>0\) and omit its subscript.

There is a set \(D\in\mathcal L\) inside \(B\) such that changing an omission at a single
\(v\notin D\) gives \(g(J)\le1.02g(J')+\tau\). The multiplier improves to \(1+\eta\) if no list
member \(Y\in\mathcal L\) satisfies \(D\cup\{v\}\subseteq Y\subseteq B\). One further property
is needed: if \(\{x_i,y_i\}\in\mathcal L\) then \(g(\{x_i\})\le\tau\).

For each \(p\) with \(g(\{p\})>\tau\) we must have \(p\in D\), by comparison with the empty
omission. Use only its edges \(pq\) with \(q\notin D\). This uses no edge twice.

\begin{enumerate}
\item If \(p=x_i\), the edge to \(y_i\) admits the improved comparison: any list member extending
\(D\) through \(y_i\) would have to be exactly the forbidden exceptional pair.
\item Otherwise, if an incident edge lies inside \(D\), then \(D\) is that edge. Every one of the
remaining \(d_p\) edges admits the improved comparison, since a triple containing the
internal edge is forbidden.
\item If all \(d_p+1\) incident edges are available, average the coarse comparisons and multiply
by \(d_p\). Since \(1.02d_p\le d_p+1\), this costs at most the sum of their double omissions
plus \(d_p\tau\).
\end{enumerate}

Summing gives \autoref{eq-spanning-tree-xc-lower-bound-omissions} (\texttt{Cross.\allowbreak{}lean}, \texttt{Score.\allowbreak{}lean},
\texttt{Factor.\allowbreak{}lean}). We explain next how to meet the hypotheses simultaneously.

\subsection{Preparing support witnesses before choosing the core}

For an exceptional pair, we will try to make some row in \(\mathcal A_j\) connected, forcing
\(v_j(T)=0\). The row must contain the \(a=4k-3\) core positions other than \(x_i,y_i,A_i\) and
omit \(x_i,A_i\). One cannot simply choose an independent row for each factor: the leaves
have to attach to endpoints in \textbf{one} tree.

Start with a pool \(G\) of size between \(2s\) and \(2s+d\). For any family \(\mathcal B\) of
\(s\)-sets of \(G\) of density \(\beta\ge n^{-2000}\), there is a rule adding at most
\(K=\lceil10^4L\rceil\) labels to a rate-\(7/8\) product mask \(R\) on \([n]\). It sees the mask
but not the independent uniform \(a\)-set \(C\) of \(G\). With failure probability at most
\(\rho/2\), where \(\rho=10^{14}L^2/n\), it gives
\[
\lemmatafit{C\subseteq S\subseteq C\cup R\cup D(R)\quad\text{for some }S\in\mathcal B.}
\]
Additions are confined to the union of the family. Here are the two ingredients.

\begin{itemize}
\item Take a uniform \(m\)-set \(U\) of \(G\) with \(m=s+da+a\), a uniform \(s\)-set \(S\) in \(U\) and an
independent request \(C\). The probability that \(S\in\mathcal B\) but no member of
\(\mathcal B\) lies between \(C\) and \(U\cup C\) is at most \(\beta K/d+2^{-K}\).
To see why, form \(d\) disjoint pairs of blocks of size \(|C\setminus S|\), one in
\(S\setminus C\) and one in \(U\setminus(S\cup C)\). Choose the new row by swapping the
blocks in any subset of pairs. Move \(C\setminus S\) to the opposite block at a random
index (swap it with the outside block there \textbf{before} the block swaps). Follow by a
uniform relabeling, which restores the original distribution after averaging. For fixed
relabeling, a miss at an index forces that bit to be constant over the successful rows
of this cube. Either there are fewer than \(K\) fixed bits, or at most a \(2^{-K}\) fraction
of rows succeed (\texttt{Blocks.\allowbreak{}lean}, \texttt{Orbit.\allowbreak{}lean}, \texttt{Shadow.\allowbreak{}lean}).
\item Weight \(U\) by its internal density of successful rows. Since \(K/d\le\rho/16\) and
\((n+1)2^{-K}\le\beta\rho/16\), at least a \(\beta/2\) fraction of all \(U\) miss at most a
\(\rho/4\) fraction of requests. Call them good and put \(b(R)=\min_{U\text{ good}}|U\setminus R|\).
A two-rate product inequality gives \(\Pr_p[b=0]\,\mathbb E_{7/8}2^b\le1\) at
\(p=m/|G|\le3/4\). Induct on the bits: the section probabilities \(a_0\le a_1\) and means
\(b_1\le b_0\le2b_1\) satisfy \(a_i b_i\le1\). The product of mixtures is largest at \(p=3/4\);
its cross terms are at most \(10/32\) since \(x=a_1b_0\le2\), \(y=a_0b_1\le1\), \(xy\le1\)
imply \(3x+7y\le10\). The diagonal terms cost at most \(22/32\). The binomial mode at \(m\)
gives \(\Pr_p[b=0]\ge\beta/(2(|G|+1))\), so \(b>K\) costs at most \(\rho/4\). Add the missing
labels of a closest good set that occur in the family (\texttt{Distance.\allowbreak{}lean}, \texttt{Rules.\allowbreak{}lean}).
\end{itemize}

Start at \(G=H\). Activate a label \(x\) for \(j\) whenever its omitted family (rows of
\(\mathcal A_j\) inside \(G\) missing \(x\)) reaches the density threshold. Store its rule, using the
first stored rule for \(j\) as the default. If the default adds \(x\), switch to the rule stored
for \(x\). The selected additions \(D_{jx}(R)\) avoid \(x\); the witness itself need only avoid
\(x\) \textbf{when \(C\) and \(R\) do}. Their union \(P_j(R)\) over active labels has size at most \(K(K+1)\).

Prune labels \(z\) with \(\sum_j p_{jz}>\delta=n^2/(10^{60}L^4)\), where
\(p_{jz}=\Pr[z\in P_j(R)]\). These loads only increase, and \(rK(K+1)\le d\delta\) pays for
at most \(d\) removals. Repeat until no new activation is needed. Stored witnesses remain valid
in the original support. The \textbf{count} of missed requests cannot increase under restriction,
and \(\binom{2s+d}a/\binom{2s}a\le2\). Thus the two possible rules together cost at most
\(2\rho\) on any final \(2s\)-set \(F\) in the pool. Choose such an \(F\) where every inactive
omitted family has uniform cube probability at most \(n^{-1000}\): averaging over \(F\) bounds the
sum of those probabilities by \(rn\cdot n^{-2000}\) (\texttt{Bank.\allowbreak{}lean}, \texttt{Prune.\allowbreak{}lean}, \texttt{Pool.\allowbreak{}lean}).

\subsection{Two lists from the numerical values}

On the fair cube on \(F\), put \(q=\lceil1000L\rceil\), \(\theta=1/(8q)\), \(w=1/(8k)\) and
\(\xi=\theta w^2\). At a starting set \(D\) and an assignment on \(D\), zero out inconsistent inputs
of \(f_j\), obtaining \(h\) with mean \(\mu\). Skip the assignment if \(2^{4k}\mu\le\tau\). Otherwise
\(\mu\ge4^{-q}\), and the Walsh coefficients satisfy
\[
\lemmatafit{\sum_U\theta^{|U|}\widehat h(U)^2\le16\mu^2.}
\]
Indeed, the two-point inequality \(((a+b)^{2q}+(a-b)^{2q})/2\le(a^2+8qb^2)^q\) iterates
using the triangle inequality in \(L^q\). For the polynomial with coefficients
\(\theta^{|U|}\widehat h(U)\), its squared \(L^{2q}\) norm is at most the displayed left side
\(M\), and its inner product with \(h\) is \(M\). Splitting at height \(2\sqrt M\) gives
\(M\le2\sqrt M(\mu+4^{-q})\) (\texttt{Branching/\allowbreak{}Moment.\allowbreak{}lean}).

Start with the empty set. At starts of sizes \(0,1,2\) in order, add \(D\cup U\) for nonempty
\(U\) disjoint from \(D\) if \(1000|\widehat h(U)|>\mu\). From this family of strong sets, at
starts of size at most three, do \textbf{one} finer step with \(10^4k\) in place of \(1000\) to form
\(\mathcal L_j\). From the same strong starts include also the sets passing the threshold
\(10^4k|\widehat h(U)|>\mu w^{|U|}\) to obtain \(\mathcal W_j\supseteq\mathcal L_j\).
Squaring the thresholds and using the weighted estimate gives
\[
\lemmatafit{\sum_{Y\in\mathcal L_j}\theta^{|Y|}\le10^{40}L^2,\qquad
 \sum_{Y\in\mathcal W_j}\xi^{|Y|}\le10^{41}L^2.}
\]
Only the last step costs a factor of order \(k^2\) (\texttt{Branching/\allowbreak{}Lists.\allowbreak{}lean}, \texttt{Num.\allowbreak{}lean}, \texttt{Lists.\allowbreak{}lean}).

Choose a largest strong set \(D\) inside the core. For a non-skipped assignment, Fourier
inversion on \(B\setminus D\) gives the core mean, with a factor \(2^{|D|}\) to undo the zeroing.
The coefficients outside the wide list contribute at most \(\mu/(10^4k)\) before this factor,
as \((1+w)^{4k}-1\le1\). The remaining terms use at most three labels, hence at most eight
terms, each at most \(\mu/1000\) by maximality. For the improved comparison, terms containing
the changed bit are each at most \(\mu/(10^4k)\); the others cancel. The mean is at least
\(0.982\cdot2^{|D|}\mu\) and the difference at most \(0.018\cdot2^{|D|}\mu\) (another factor
\(1/(10k)\) in the improved case). A skipped assignment costs at most \(\tau\) (\texttt{Ratio.\allowbreak{}lean}).

\subsection{A simultaneous choice, without conditioning away collisions}

Sample the \(4k\) core positions independently and uniformly in \(F\). A fixed \(u\)-set occurs
among \(h\) positions with probability at most \((h/|F|)^u\). The list costs above bound the
probability of a listed pair at \(x_i,y_i\) by \(\alpha_2=10^{52}L^4/n^2\) and a listed triple at
specified positions by \(\alpha_3=10^{58}L^5/n^3\). To exclude four labels in the wide list,
first exclude a contained member of size at least four, then four labels from the union of
its members of size at most three. That union has size at most \(3\cdot10^{41}L^2/\xi^3\).
Together these failures cost at most \(\alpha_4=10^{306}L^{48}/n^4\) per factor.

For each branch independently given the labels, draw a rate-\(7/8\) mask \(R_i\) off \(x_i,A_i\).
This conditioning costs at most \(64\). At a listed pair active at \(x_i\), request the other
\(a\) positions, excluding \(x_i,y_i,A_i\). Before conditioning the mask, given the pair, a
full-size request is uniform in \(F\) and \(A_i\) is still uniform. Pay for a missed full-size
request or an added \(A_i\), at cost at most \(64(2\rho+K/|F|)\) given the pair. On a distinct
draw, containment now ensures that the witness omits both \(x_i\) and \(A_i\).

Forbid \(z\in F\) to attach to \(A_i\) if \(z\in R_i\) or \(z\in P_j(R_i)\) for any factor with a
listed pair there. The conditional probability is at most \(7/8+64\sum_j\mathbf1_{\{\text{pair listed for }j\}}p_{jz}\).
These bounds depend on disjoint pairs of sampled positions, so they average independently,
each to at most \(7/8+64\alpha_2\delta\le15/16\). Put \(b=2s\). Including collisions, the total
failure probability is at most
\[
\lemmatafit{\frac{(4k)^2}{b}+r\alpha_4+12rk^2\alpha_3+
 64rk\alpha_2(2\rho+K/b)+b(15/16)^k<1.}
\]
The threshold \(L\ge10^4\) gives \(n\ge10^{320}L^{50}\); each term is below \(1/8\).
See \texttt{Select.\allowbreak{}lean}, \texttt{Costs.\allowbreak{}lean} and \texttt{Expense.\allowbreak{}lean}.

Choose any permitted attachment for each free vertex. An active exceptional witness contains
all centers, all other branches and possibly \(y_i\). Its free leaves attach to present
endpoints, and its vertices outside \(F\) attach to \(c_1\). Thus it is connected. With \(v_j(T)>0\)
only an inactive exception is possible, and then \(g_j(\{x_i\})\le2^{4k}n^{-1000}\le\tau\).
This proves the last property needed for \autoref{eq-spanning-tree-xc-lower-bound-omissions}.
\texttt{Tight.\allowbreak{}lean}, \texttt{Actual.\allowbreak{}lean}, \texttt{Finite.\allowbreak{}lean} and \texttt{Lower.\allowbreak{}lean} assemble the contradiction;
\texttt{XC.\allowbreak{}lean}, \texttt{Results.\allowbreak{}lean} and \texttt{Minors.\allowbreak{}lean} give the \hyperref[near-cubic]{consequences}.

\section{Three logarithms}\label{lemmata-page-three-log}

The \hyperref[three-log]{refined bound} follows the plan of the
\hyperref[lemmata-page-near-cubic]{near-cubic proof}. Fix a proposed factorization of the surviving rows of one
size, choose one tree after seeing it, and compare rows of that column which omit one or two
adjacent vertices of a fixed core. The exact slacks have a surplus that the products cannot
match. This page describes what changes. All estimates are explicit, and the threshold
\(\ln\ln n\ge500000\) serves only to separate the absolute constants. Write \(L=\ln n\) and
\(a=L^{1/50}\), so that \(L^3=a^{150}\).

\subsection{Longer arms and a weighted surplus}

The core again has a path of centers \(c_1,\ldots,c_k\), now with \(k=\lceil a^{54}\rceil\), but
every center carries a longer arm
\[
\lemmatafit{c_i - x_{i,t} - \cdots - x_{i,0} - A_i ,\qquad t=2+\lceil(\ln a)/4\rceil .}
\]
There are \(m\le a^{55}\) core positions. The endpoints \(A_i\) are never omitted; the other
positions form the interior \(I\) with edge set \(E\). For a vertex \(v\in I\) let \(d_v\) be its
degree in the core minus one. As before, omitting \(v\) gives slack \(d_v\), and omitting both ends
of an edge \(vw\in E\) gives slack \(d_v+d_w-1\).

Direct the edges of \(E\) towards \(c_1\), and give the edge leaving \(x_{i,h}\) the weight
\(R^{-\max(0,t-1-h)}\) with \(R=10^{150}\); edges between centers get weight one. Write \(w_e\) for
these weights and put \(\alpha_v=d_vw_v\), where \(w_v\) is the weight of the edge leaving \(v\)
(one at the centers), except that \(\alpha_v=0\) at the tips \(x_{i,0}\). Then
\[
\lemmatafit{\sum_{v\in I}\alpha_vd_v=P+1-kR^{1-t},\qquad
  P=\sum_{vw\in E}w_{vw}(d_v+d_w-1)\le5m,}
\]
and \(kR^{1-t}\le1/4\). Indeed, the unweighted surplus is one, and each change of weight along an
arm cancels between the two slacks at its lower end, except at the tips. So the tips no longer
need to be paid for: a single omission at a tip has coefficient zero. See \texttt{Three/\allowbreak{}Gap.\allowbreak{}lean} and
\texttt{Three/\allowbreak{}Weight.\allowbreak{}lean} (\texttt{ThreeLog.\allowbreak{}weighted\_\allowbreak{}gap}).

The rows are completions. On a pool of \(3s\) surviving vertices choose disjoint sets \(F\) and
\(W\) of \(s\) vertices each; all core vertices lie in \(F\). Every \(X\subseteq F\) is completed to an
\(s\)-row by a fixed choice of \(s-|X|\) vertices of \(W\), and averages are taken over a uniformly
random \(X\) with prescribed core part. The completion map may be chosen after seeing the row
factors.

\subsection{Two systems of support rules}

As in the \hyperref[lemmata-page-near-cubic]{near-cubic proof}, each product stores rules that complete a request
to a row of its support inside a random mask of rate \(7/8\) plus a few added vertices, with a
main rule and alternatives for the active omitted vertices. There are now two such systems.

\begin{center}
\begin{tabular}{lllll}
\hline
system & density threshold \(\gamma\) & fixed bits \(b\) & failure rate \(\rho\) & inactive mass \(\nu\) \\ \hline
ordinary & \(n^{-2000}\) & \(K=\lceil10^4L\rceil\) & \(a^{110}/n\) & \(n^{-1000}\) \\
higher cutoff & \(L^{-100}\) & \(Q=\lceil1000\ln L\rceil\) & \(a^{60}/n\) & \(L^{-80}\) \\
\hline
\end{tabular}
\end{center}

The block-interchange argument uses \(d=\lfloor n/a^{57}\rfloor\) pairs of blocks. If \(j\)
coordinates are fixed across the successful bit strings, a failure at a success has probability
at most \(j/d\) over the distinguished index; if \(j>b\), the fraction of successes times this bound
is at most \((b+1)2^{-b}/d\). Because the tail is also divided by \(d\), the number \(b\) of fixed
bits may be much smaller than the number \(K\) of added vertices, and the higher cutoff can use
\(b=Q\). Loads are charged per vertex and pruned at \(\delta=n^2/(10^{400}L)\); this removes at most
\(s\) vertices of the pool. Inactive omissions have mass at most \(n^{-500}\) in the ordinary system.
At the higher cutoff, at most an \(L^{-40}\) fraction of the products have to fall back on the
ordinary system. See \texttt{Three/\allowbreak{}Locks.\allowbreak{}lean}, \texttt{Three/\allowbreak{}Repair.\allowbreak{}lean} and \texttt{Three/\allowbreak{}Stock.\allowbreak{}lean}.

\subsection{Three numerical tests}

The comparisons of \hyperref[lemmata-page-near-cubic]{Fourier lists} are applied to completed functions, in three
versions per product.

\begin{center}
\begin{tabular}{lllll}
\hline
version & function & cutoff & final precision & price if unsuccessful \\ \hline
ordinary & normalized row factor & \(n^{-500}\) & \(10m\) & \(20480m\sigma\) \\
fine & clipped scales & \(\sigma=L^{-10}\) & \(10m\) & \(288/u\) \\
coarser & clipped scales & \(\sigma\) & \(u=a^{24}\) & \(1\) \\
\hline
\end{tabular}
\end{center}

The clipped functions are \(\min(1,2^\ell f/(8n))\) for \(0\le\ell\le m\). Seeing a coefficient,
one can choose a scale with restoration factor at most eight and no clipping loss on singletons;
on double omissions a loss only helps. Each version uses one list at the fixed precision \(R\) and
one at its final precision, built from the same strong sets. Tiny masked means are controlled
without a factor \(2^m\) (\texttt{Three/\allowbreak{}Rare.\allowbreak{}lean}), and \texttt{Three/\allowbreak{}Calm.\allowbreak{}lean} gives a strong set \(D\) of at
most three core vertices: changing a bit outside \(D\) changes the conditional mean by a factor at
most \(1+1/50\), and at most \(1+1/(50v)\) at precision \(v\in\{R,p\}\) if no listed extension of \(D\)
through that bit lies in the core, up to \(80\) times the cutoff.

\subsection{One tree for all products}

Core positions are drawn independently and collisions are paid for. A listed pair at consecutive
arm positions \(x_{i,h},x_{i,h+1}\) with an active lower vertex \(x_{i,h}\) needs a connected support
row. This row omits \(A_i\) and \(x_{i,0},\ldots,x_{i,h}\), may or may not contain \(x_{i,h+1}\),
contains all other core positions, and contains no free vertex owned by branch \(i\); inactive
lower vertices are handled by their small mass. A free vertex is given to a branch only if it avoids that branch's mask, the
auxiliary sets and the switched repairs of the listed active pairs there. Choosing the remaining
vertices of an arm along a walk among the admissible vertices keeps each branch available with
probability at least \(1000^{-(t+3)}\), independently across branches, so some free vertex lacks an
owner with probability at most \(2s(1-1000^{-(t+3)})^k\le1/8\) (\texttt{Three/\allowbreak{}Opening.\allowbreak{}lean},
\texttt{Three/\allowbreak{}Owners.\allowbreak{}lean}). Each product \(j\) is charged a failure price \(e_j\), and
\texttt{Three/\allowbreak{}Fees.\allowbreak{}lean} and \texttt{Three/\allowbreak{}Expense.\allowbreak{}lean} show that one experiment yields a tree with
\(\sum_je_j<1\), including collisions, auxiliary exclusions and owners.

\subsection{The contradiction}

For each product use the first successful version. With \(g(J)\) its mean over completions with
core part \(I\setminus J\),
\[
\lemmatafit{\sum_v\alpha_vg(\{v\})\le\Bigl(1+\frac1{500m}\Bigr)\sum_{vw\in E}w_{vw}\,g(\{v,w\})
   +80nm\tau+\frac{e_j}4 ,}
\]
spending only edges from \(D\) to its complement, so that no edge is used twice
(\texttt{Three/\allowbreak{}Score.\allowbreak{}lean}, \texttt{Three/\allowbreak{}Protect.\allowbreak{}lean}, \texttt{Three/\allowbreak{}Switch.\allowbreak{}lean}). Multiplying by the right
coefficients and summing, the left side is at least \(P+3/4\), while the right side is below it,
since \(P\le5m\), \(80rnm\tau\le1/4\) and \(\sum_je_j<1\) (\texttt{Three/\allowbreak{}Finite.\allowbreak{}lean}). The public statements
are assembled in \texttt{Three/\allowbreak{}Lower.\allowbreak{}lean}, \texttt{Three/\allowbreak{}XC.\allowbreak{}lean} and \texttt{ThreeLogResults.\allowbreak{}lean}.

\subsection{Why three logarithms}

\texttt{ThreeLog.\allowbreak{}Criteria.\allowbreak{}ceiling} (\texttt{Three/\allowbreak{}Ceiling.\allowbreak{}lean}) shows that the explicit conditions of this
argument force \(r(\ln n)^3<n^3\) for every choice of their parameters. Roughly, the cutoff forces
\(L\le3q\) for the moment parameter \(q\); the ordinary witnesses and the inactive omissions force
\(\gamma\rho\le1\) and \(K\ge L\); and the pair rate, the load condition and pruning together give
\(10^9rKq^2\le s^3\). Going further requires changing a part of the argument, for instance the
accounting of simultaneous support witnesses.

\paragraph{Note.} Formalizes Theorems 1.1 to 1.3 and 4.10, the nonnegative-rank lower bound in Corollary 4.12, Propositions 5.1 and 5.2, and Lemma A.1 and Corollary A.2 of \citet{pelleriti2026near}, numbered as in its second arXiv version. The refinement to three logarithms and the sharper covering bounds (the leading term of the fractional covering number, and covers of a single row size) are additions to the entry, not results of the paper.

\paragraph{Acknowledgements.} This research was conducted in the context of the Agentic AI in Mathematics (EF-LiOpt-3) project at the Berlin Mathematics Research Center MATH\(^+\) (EXC-2046/2, project ID 390685689), funded by the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) under Germany's Excellence Strategy. This work has been partially supported by OpenAI's Academic Researchers program.

\paragraph{AI disclosure.} Generative AI was used extensively to develop the double-broom and near-cubic lower bounds, the fractional-cover and single-layer arguments, and the sparse-graph consequences. Its use also included the Lean formalization, the port to this archive, independent proof reviews and replay, and the accompanying exposition. The formal proofs were replayed by the archive checker. The authors take responsibility for the final content.

\section*{Lemmata provenance}
This manuscript is a static export of \href{https://lemmata.iol.berlin/abs/2612.00025}{the canonical entry (lemmata:2612.00025)}.
Lemmata checked the formal statements in Lean's kernel in this published snapshot;
that check is not a verification of the prose. The pinned manuscript source (\href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/docs/spanning-tree-xc-lower-bound/index.md}{\texttt{index.md}}, \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/docs/spanning-tree-xc-lower-bound/sharp.md}{\texttt{sharp.md}}, \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/docs/spanning-tree-xc-lower-bound/near-cubic.md}{\texttt{near-cubic.md}}, \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/docs/spanning-tree-xc-lower-bound/three-log.md}{\texttt{three-log.md}})
and the Lean files below are from release commit \texttt{ec25d6e58c54}.
The web verification panel and embedded Lean listings are not reproduced here.
This export retains the entry's \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} license and contributor credit.
\begin{itemize}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/Statement.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}Statement.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/Main.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}Main.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/Bridge.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}Bridge.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/Binomial.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}Binomial.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/MinorStatement.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}MinorStatement.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/Minor.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}Minor.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/SparseGraphs.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}SparseGraphs.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/Sharp/Matrices.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}Sharp/\allowbreak{}Matrices.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/Sharp/SharpStatement.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}Sharp/\allowbreak{}SharpStatement.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/Sharp/Refinements.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}Sharp/\allowbreak{}Refinements.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/NearCubic/Statement.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}NearCubic/\allowbreak{}Statement.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/NearCubic/Results.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}NearCubic/\allowbreak{}Results.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/NearCubic/Minors.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}NearCubic/\allowbreak{}Minors.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/NearCubic/ThreeLogStatement.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}NearCubic/\allowbreak{}ThreeLogStatement.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/NearCubic/ThreeLogResults.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}NearCubic/\allowbreak{}ThreeLogResults.\allowbreak{}lean}}
\item \href{https://github.com/ZIB-IOL/lemmata/blob/ec25d6e58c546781d159b0ae4a5358d37c368dc5/lean/Lemmata/SpanningTreeXcLowerBound/Sharp/Fractional.lean}{\texttt{lean/\allowbreak{}Lemmata/\allowbreak{}SpanningTreeXcLowerBound/\allowbreak{}Sharp/\allowbreak{}Fractional.\allowbreak{}lean}}
\end{itemize}

\end{document}